\documentclass[11pt,a4paper]{amsart}
\usepackage[margin=2.55cm]{geometry}
\usepackage{amsmath,amssymb,mathtools,booktabs,enumitem}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{17,47,75}
\definecolor{sea}{RGB}{0,95,91}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Cubic scaling and the logarithmic transition in the random asymmetric traveling salesman problem},pdfauthor={Jack Kenter},pdfsubject={Probability and combinatorial optimization},pdfkeywords={random assignment, asymmetric traveling salesman problem, near-optimal tours, Hamming distance}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newcommand{\E}{\mathbb E}

\newcommand{\Exp}{\operatorname{Exp}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\ind}{\mathbf 1}

\title[Cubic scaling and the transition in random ATSP]{Cubic scaling and the logarithmic transition in the random asymmetric traveling salesman problem}
\author{Jack Kenter}
\thanks{Independent researcher. Contact: \href{mailto:jackkenter.research@gmail.com}{\texttt{jackkenter.research@gmail.com}}.}
\date{22 December 2026. Preprint, not peer-reviewed.}
\subjclass[2020]{Primary 60C05; Secondary 05C80, 90C27, 90C35}
\keywords{random assignment, asymmetric traveling salesman problem, near-optimal solutions, Hamming distance, random permutations}
\begin{document}
\raggedbottom
\begin{abstract}
How much more must a directed tour cost if at least a fraction $x$
of the outgoing arcs of the cheapest tour must change? For independent
rate-one exponential costs we prove that the entire minimum excess
curve converges uniformly in probability to the random assignment
profile, including at complete disagreement. The excess is
asymptotic to $\kappa x^3$, with the assignment coefficient
$0.532831235<\kappa<0.532831236$, uniformly on shrinking windows
above $\sqrt{\log n/n}$. The logarithmic factor is necessary.
With high probability the same second-cheapest tour meets every
positive quota up to a constant times $\sqrt{n\log n}$ changed arcs.
Its excess has order $\sqrt{\log n}/n^{3/2}$ in probability.
The minimum excess per changed arc, multiplied by $n^2$, has
asymptotically exponential survival of rate $1/2$, with relative
error tending to zero uniformly up to any fixed multiple of $\log n$.
The proof separates short-cycle costs common to competing tours
from the cost of meeting the distance constraint.
\end{abstract}
\maketitle
\tableofcontents

\section{How much does it cost to change a tour?}\label{sec:intro}

A tour is an assignment of one successor to each city, with the
additional requirement that the successors form a single cycle.
Dropping this requirement barely changes the minimum total cost
in the random model. It does change how many arcs one can ask to
replace before the cheapest alternative depends on the quota.
For assignment the boundary of uniform cubic scaling is of order
$\sqrt n$ changes. For tours we find an extra factor $\sqrt{\log n}$.

Let $Y=(Y_{ij})_{i,j\le n}$ have independent rate-one exponential
entries and let $n\ge3$. Use total cost and two versions of distance:
\[
 E(P)=\sum_i Y_{i,P(i)},\qquad
 \Delta(P,Q)=|\{i:P(i)\ne Q(i)\}|,\qquad d(P,Q)=\Delta(P,Q)/n .
\]
Write $\sigma$ for the cheapest permutation and $\tau_*$ for the
cheapest member of $\mathcal T_n$, the set of single $n$-cycles.
They are unique almost surely. The independent diagonal belongs
only to the assignment problem. The hard curves, imposing the
quota separately on every realization, are
\begin{align*}
 F_n(x)&=\min_{P\in S_n:\, d(P,\sigma)\ge x}\{E(P)-E(\sigma)\},\\
 A_n(x)&=\min_{P\in\mathcal T_n:\,d(P,\tau_*)\ge x} r(P),
 & r(P)&=E(P)-E(\tau_*).
\end{align*}
Both are nondecreasing, vanish at zero and are finite through one:
the reverse tour changes every outgoing arc. A real quota $x$
requires at least $\lceil nx\rceil$ changes. In particular the
reference for the second curve is itself a tour.

Use $\mathcal F$ and $\kappa$ from \cite[Theorems 1.1--1.3]{K}.
For assignment $F_n$ converges uniformly in probability on $[0,1]$
to the continuous increasing profile $\mathcal F$, with
$\mathcal F(x)\sim\kappa x^3$ at zero. The assignment relative
cubic asymptotic holds uniformly for
$n^{-1/2}\ll b_n\le x\le c_n\to0$. Here $\ll$ denotes little-oh.
Set
\[
 L=\lceil\log_2 n\rceil,\quad w=\log L,\quad D=\sqrt{nL},
 \qquad d_0=D/n,\quad t=d_0^3,\quad v=t/L=D/n^2 .
\]
All other logs are natural. The notation $\Theta_{\Pr}$ means
tightness and tightness away from zero after dividing by the
indicated scale. All windows below are deterministic.

\begin{theorem}[Profile and window]\label{thm:window}
For $d_0\ll b_n\le c_n\to0$,
\[
 \sup_{b_n\le x\le c_n}\left|A_n(x)/x^3-\kappa\right|
       \xrightarrow{\Pr}0,\qquad
       0.532831235<\kappa<0.532831236.
\]
Moreover,
\[
 \sup_{0\le x\le1}|A_n(x)-\mathcal F(x)|\xrightarrow{\Pr}0,
 \qquad
 \sup_{b_n\le x\le1}|A_n(x)/\mathcal F(x)-1|\xrightarrow{\Pr}0 .
\]
Conversely, if $0<b_n\le c_n\le1$, $b_n/d_0\to0$ and
$c_n/b_n\to\infty$, then for every fixed $0<c<C$,
\[
 \Pr\{c x^3\le A_n(x)\le C x^3
          \text{ for all }b_n\le x\le c_n\}\longrightarrow0 .
\]
\end{theorem}

\begin{theorem}[The first alternative]\label{thm:first}
Write $B_n$ for the excess of the second-cheapest tour. There is
an absolute $a>0$ such that
\[
 \Pr\{A_n(x)=B_n\text{ for all }0<x\le a d_0\}\to1,
 \qquad B_n=\Theta_{\Pr}(v).
\]
The minimum price per changed arc satisfies, for each fixed $C>0$,
\[
 Z_n=n^2\min_{P\in\mathcal T_n\setminus\{\tau_*\}}
               \frac{r(P)}{\Delta(P,\tau_*)},\qquad
 \sup_{0\le z\le CL}|e^{z/2}\Pr(Z_n>z)-1|\longrightarrow0 .
\]
Both the second-cheapest tour and the minimizing tour in the ratio
differ from $\tau_*$ on $\Theta_{\Pr}(D)$ rows.
\end{theorem}

Thus for $0<y\le a$ the scaled cost $A_n(yd_0)/t$ converges to
zero uniformly in probability, although the assignment limit in
these units is $\kappa y^3$. This locates a boundary in order for
expanding windows. It neither asserts failure at every smaller
individual quota nor identifies the limiting curve for general
fixed $y$. Theorem~\ref{thm:marked} below also keeps track of
the competitors after subtracting the first supporting line.

\subsection{Related results and the distinction between scales}
Aldous and Percus \cite{AP} proposed studying the relation between
disagreement and cost in random optimization problems. Their
random-link traveling salesman model has one length per unordered
pair. We use independent prices on ordered arcs. The assignment
input comes from \cite{K}. Kenter \cite{K} and D'Ambrosio
\cite[Theorems A and B]{DM} obtained the limiting curve and its
cubic coefficient (size limit first) simultaneously and independently
for bipartite assignment and nonbipartite matching. Both also give
moving cubic-order bounds for \emph{square assignment}; see in
particular \cite[Theorem~1]{DM}. The tour constant comes from assignment.

Karp \cite{Karp}, Dyer and Frieze \cite{DF} and Frieze and Sorkin
\cite{FS} studied the cost of patching or the gap between the two
unconstrained optima. For example \cite[Theorem 1]{FS} bounds the
gap by $O(\log^2 n/n)$ with high probability for uniform costs.
The separation of matching from city labels has an important
precedent in \cite[\S3.2]{FS}. Fresh cheap arcs and changes of
successors also occur in the perturbed-digraph setting of
Frieze and Michaeli \cite{FM}. A bound for the two minima alone
does not supply a tour far from the winning tour. Even an error
of order $1/n$ would be larger than the cubic budget $t$ at our
transition.

We use substantial parts of D'Ambrosio's analysis of exact
asymmetric TSP \cite{D}, specifically the full exponential
experiment inside that paper. Its one-round search obstruction
concerns a short-cycle cutoff $\sqrt n/L^{3/2}$, not a Hamming
quota. Its polynomial running-time theorem and the distinct
expected-time theorem \cite{DE} are not inputs. We use the
rectangular tree law, erasure, path construction, conjugation and
the final joining argument from \cite{D}. We specify below when we
extend the ranges of those arguments. In particular the completion
of one low-cost center uses \cite[\S\S7--10]{D} at its original
scale; completing a chosen distance competitor requires the
different estimates of Section~\ref{sec:switches}.

\subsection{Proof map}
There are two distinct obstructions. The tour must break the small
cycles of the assignment. Even after these costs are paid, each
competitor must still pass the single-cycle test.
\begin{enumerate}[leftmargin=*,label=\arabic*.]
\item Section~\ref{sec:profile} proves the entire absolute profile
and the easier relative range. A five-edge exchange keeps a tour
connected while removing its last agreements with the winner.
This argument needs only the stated assignment results and
elementary permutation and graph estimates.
\item Sections~\ref{sec:structure}--\ref{sec:selection} isolate the
common short-cycle cost. The key distributional step is that an
ordinary assignment array can be used again after a cheapest deletion
from a uniform set, provided the selected positions are forgotten.
For estimates that retain these positions we integrate prices in
reverse. This distinction makes it possible to compare different
ways of breaking the same cycles.
\item Sections~\ref{sec:switches}--\ref{sec:window} reserve switches
away from a chosen competitor and complete it at negligible relative
cost. Appendix~\ref{sec:rate} gives the quantitative version of the
assignment estimate used after selection. It uses estimates inside
\cite[\S11]{K}, not merely convergence of the assignment curve.
\item Sections~\ref{sec:local}--\ref{sec:first} bound how many new
cells close alternatives can use. An injective price change excludes
close competitors at excess $o(t)$. A different price change gives
the law of the first slope. Together they give the plateau and the
converse window bound.
\end{enumerate}
All products of permutations act rightmost first. We fix measurable
tie rules throughout, using independent randomness for ties in
cycle lengths. Statements with high probability refer to the limit
$n\to\infty$. Constants in estimates may change between displays.

\section{From selected assignments to the full tour profile}\label{sec:profile}

Patching a quota optimizer can lose distance in two ways: the patch
changes rows, and the reference permutation moves from $\sigma$ to
$\tau_*$. At distance one there is no room to increase the original
quota. We handle that endpoint by removing the last agreements one by one.

\begin{proposition}\label{prop:coarse}
For an absolute constant $C$, with probability tending to one,
\[
 0\le E(\tau_*)-E(\sigma)\le C(\log n)^3/n,\qquad
 d(\tau_*,\sigma)\le C n^{-1/3}\log n .
\]
For every deterministic $0<b_n\le c_n\to0$ with
$n^{-1/3}\log n=o(b_n)$,
\[
 \sup_{b_n\le x\le c_n}
 \left|A_n(x)/x^3-\kappa\right|\xrightarrow{\Pr}0 .
\]
Moreover $\sup_{0\le x\le1}|A_n(x)-\mathcal F(x)|\xrightarrow{\Pr}0$.
\end{proposition}

Throughout this section put $h=\log n$ and $H=\log h$. We use
\cite[Theorems 1.1--1.3]{K}: the corresponding cubic estimate for $F_n$
holds if $nb_n^2\to\infty$, and $F_n$ converges uniformly in probability
on $[0,1]$ to the continuous increasing function $\mathcal F$, with
$\mathcal F(x)\sim\kappa x^3$ at zero.

\subsection{Patching a selected assignment}

Set $X_{ij}=Y_{i,\sigma(j)}$. An \emph{aligned rule} is $\pi=\sigma\circ f(X)$ for any
specified measurable permutation-valued function, possibly depending on $n$. This includes
$\sigma$ and an assignment attaining $F_n(x)$ for each deterministic $x$, by optimizing in
$X$ relative to the identity. Products act rightmost
first.

\begin{lemma}\label{prof:patch} For each such rule, except with probability $O(h^{-5})$,
some tour $T$ differs from $\pi$ in at most $30h^2/H$ rows,
with
\[
E(T)\le E(\pi)+e_n,\qquad e_n=C_0 h^3/n,\qquad C_0=30\cdot10^9 .
\]
All inserted edges have cost at most $r=10^9 hH/n$. Constants and failure bounds do not
depend on the rule. This is not a single event for all rules and the cost bound is
one-sided.
\end{lemma}
\begin{proof}
As in \cite[Section 3.1]{K}, permuting columns preserves the density; on the unique-optimum
set, $Y\leftrightarrow(\sigma,X)$ is bijective and each value of $\sigma$ gives the same
density on the chamber where the identity wins. Thus given $X$, $\sigma$ and hence $\pi$ are
uniform. In particular $\pi$ is independent
of
\[
Z_{ij}=Y_{i,\pi(j)}=X_{i,f(X)(j)}.
\]
No independence of the entries of $Z$, or equality of its law for different rules, is
asserted. A directed arc $i\to j$ in the aligned graph means $Z_{ij}\le r$. A simple
directed cycle $\gamma$ of length $\ell$ provides a change $\pi\mapsto\pi\gamma$ costing at
most $\ell r$ extra: on its support the new entries are $Z_{i,\gamma(i)}$. This remains true
on disjoint successive
supports.

For a related separation of labels from a second assignment and the use of switch families
see \cite[Section 5]{D}. Here we need a uniform error bound for arbitrary aligned
selections.

\paragraph{A single test.}

Take one vertex $v$ of one cycle and $\ell-1$ vertices of a second. For a specified cycle
$\gamma=(v,u_2,\ldots,u_\ell)$, if the second cycle induces a uniform cyclic order on the
marked $u$'s, the chance of merging the two into one by right multiplication is $2/\ell$ for
even $\ell$, zero for odd
$\ell$.

Indeed, on the marked points the first-return permutation after the change is $\beta\gamma$,
with $\beta$ the old first return. From $i$ one follows the old path out of $\gamma(i)$
until the next mark. Every piece of both cycles is accounted for. Now $\beta$ fixes $v$ and
is a uniform $m$-cycle on the other marks, $m=\ell-1$. The conjugate
$\gamma\beta=(v\,u_2)(u_2\,\cdots\,u_\ell)\beta$ inserts $v$ into one cycle of the product
on those $m$
marks.

The full-cycle product formula is classical \cite[Application 3]{Zagier}. We give a
derivation; see also \cite[Section 8]{D} for the scalar argument. On the coordinate-sum-zero
subspace $V$ of $\mathbb R^m$ a permutation $P$ has $\det(I-P|_V)=m$ if it is one cycle,
zero otherwise: a full cycle gives $\det(I-zP|_V)=1+z+\cdots+z^{m-1}$, and additional cycles
give fixed vectors. The coefficient of $(-z)^j$ is the trace on $\bigwedge^j V$, by the
principal-minor expansion. Thus that trace for a full cycle is
$(-1)^j$.

The average action of a uniform full cycle on $\bigwedge^j V$ is scalar. To see this for
$1\le j<m$, on $\bigwedge^j\mathbb R^m$ any matrix commuting with all permutations has at
most two free entries in the oriented subset basis. For subsets $A,B$ with $|A\setminus
B|\ge2$, a transposition in $A\setminus B$ negates the basis vector for $A$ and fixes the
one for $B$, forcing that entry to vanish. The pairs with $|A\setminus B|=0$ or 1 each form
one orbit for their given difference size; in each orbit one entry determines all the others
up to sign. The two nonzero invariant summands $\bigwedge^j V$ and
$\mathbf1\wedge\bigwedge^{j-1}V$, with $\mathbf1$ the all-ones vector, already give two
independent commuting projections. The conjugacy average on the full exterior power
commutes, hence is a linear combination of these projections and restricts to a scalar on
$\bigwedge^j V$; $j=0$ is trivial. Its scalar is $(-1)^j/\binom{m-1}j$. Expanding the
determinant for the fixed cycle times the random one and taking traces gives the
probability
\[
\frac1m\sum_{j=0}^{m-1}\frac{(-1)^j}{\binom{m-1}j}
=\int_0^1\sum_{j=0}^{m-1}(-x)^j(1-x)^{m-1-j}\,dx
=\int_0^1((1-x)^m-(-x)^m)\,dx .
\]
This gives the claimed values, including $\ell=2$.

\paragraph{Obtaining enough neighbors.}

The uniform permutation $\pi$ has at most $10h$ cycles and its largest cycle $G$ has size at
least $n/(20H)$, except with probability $o(h^{-6})$. Indeed independent insertions start
cycles with probabilities $1/j$; exponential Markov at $\log 10$ bounds the first failure by
$\exp((9-10\log 10)h+O(1))$. On exposing the cycle of the least remaining point with $R$
points left, the remainder is uniform from 0 to $R-1$, hence can be taken as $\lfloor
RU\rfloor$ with fresh uniform $U$. If all cycles are too short, after $k=\lfloor10H\rfloor$
steps more than half remain. The sum of $k$ independent $-\log U$'s is then below $\log2$,
of probability at most
$(\log2)^k/k!$.

Break size ties independently and uniformly. Using independent randomness split the vertex
set of $G$ uniformly into four labeled parts $P_+,Q_+,P_-,Q_-$ as equal as possible. Given
just the sizes and $Z$, each is marginally a uniform subset of size at least $n/(100H)$ on
the size event.
For
\[
s=\left\lceil\frac{n}{10^6 h}\right\rceil,\qquad U_0=\frac{n}{20000H},
\]
we claim, apart from $O(n^{-8})$ additional failure, that:

\begin{enumerate}
\item Every two aligned sets of size $s$ have an arc from the first to the second.
\item For every nonempty $A\subset[n]$, $|A|\le s$, in either direction and for each of the
four parts
$S$,
   \begin{equation}
   |N^\pm(A)\cap S|\ge \min(1000h|A|,U_0). \label{prof:eq1}
   \end{equation}
\end{enumerate}
Here we count the full bipartite neighborhoods, possibly including self-labels. All uses
below are between disjoint sets or explicitly discard used
vertices.

For the proof first work in the original bipartite array. All the bipartite graph properties
proved in this paragraph are invariant under column permutations. The empty-rectangle bound
for 1 is $\exp(2s\log(en/s)-rs^2)$, since $rs\ge1000H$ and $\log(en/s)=H+O(1)$. All degrees
are at least $nr/2$ except with superpolynomially small probability. On this event the
neighborhood of each $a$-set on either side has size at least $\min(anr/100,n/100)$ except
for a further such error. Indeed if confined to $b=\lfloor\min(anr/100,n/100)\rfloor$
vertices, there must be at least $anr/2$ edges in this rectangle. Since $p=1-e^{-r}\le r$,
the union bound at size $a$ is at
most
\[
2(en/a)^a(en/b)^b(2eb/n)^{anr/2}.
\]
Writing $z=\log(n/b)\ge\log100$, its log is at most $\log
2+a(1+h)+anr[(1+z)/100-(z-\log(2e))/2]\le -anr$ eventually. Sum over
$a$.

Now condition on $Z$ satisfying these invariant properties and on the cycle sizes. For each
fixed $A$ of size $a$, the intersection in \eqref{prof:eq1} is hypergeometric with mean at
least $\min(10^5ha,n/(10000H))$. The chance of falling below half the mean is at most the
exponential of minus one eighth the mean. In the linear range sum against $n^a$; in the
capped range the log of the total number of sets of size at most $s$ is
$O(s\log(en/s))=o(n/H)$. This proves \eqref{prof:eq1}, with no assumption of independence
between
parts.

\paragraph{Reserving all trials before looking at the order.}

Expose $Z$, the vertex sets, split, and all cycles other than the order of $G$. Choose one
representative of each other cycle by its labels. The following deterministic construction
uses only these data, resolving all choices by labels.
Put
\[
t=\lceil h/H\rceil,\quad \ell=2t+6,\quad K=\lceil3\ell H\rceil,\quad q=\lceil20h\rceil .
\]
Eventually $\ell\le3h/H$, $K\le10h$. We build $K$ cheap $\ell$-cycles through each
representative. The obstacle is that earlier paths can already occupy order $h^3$ vertices,
more than the guaranteed degree of one representative. Reserving two steps gives order $h^2$
starting points per side; their joint neighborhood can outgrow all earlier paths. All other
vertices are in $G$ and will be \emph{globally disjoint across all trials}, successful or
not.

\paragraph{Reserve two steps.} For each representative $v$, assign $q$ distinct
out-neighbors in $P_+$ and to each of these assign $q$ distinct out-neighbors in $Q_+$. All
vertices assigned at each level are distinct across all parents. Indeed \eqref{prof:eq1}
gives Hall's condition after replacing each parent by $q$ copies: at most $10hq$ parents
occur and the cap does not bind. Do the same in reverse with $P_-,Q_-$. Protect every
assigned vertex. Their total number is at most $2(10h)q(1+q)<10^4h^3$ eventually. Distinct
first steps will be used for different trials at the same
representative.

\paragraph{Connect the two sides.} Process all trials in a fixed order. On each side at $v$,
at least $q-K\ge10h$ first steps remain unused. Start at layer zero with all their assigned
second-level vertices, at least $200h^2$ and at most $q^2<s$. Grow forward in $Q_+$ for $t$
further steps, backward in $Q_-$ for $t+1$. On each side form the next layer from neighbors
of the current one, excluding every protected vertex, every vertex on previously selected
trial paths, and all layers so far. Keep a parent and trim to $s$ whenever possible. The
starting vertices are protected but allowed as seeds
only.

There are at most $10hK\ell$ previous path vertices, so the first two exclusions together
cost less than $2\cdot10^4h^3$ vertices. For a current layer of size $a$ before the first
cap hit, all layers so far have total size at most $2a$ by induction. Since $a\ge200h^2$,
\eqref{prof:eq1} supplies at least $\min(ha,s)$ vertices after exclusions: $1000ha$ more
than suffices, and $U_0\gg s+h^3$. After hitting $s$ the supply is at least
$\min(1000hs,U_0)$, which exceeds $(t+3)s+2\cdot10^4h^3$ eventually, since $U_0/(ts)\to50$.
Thus each later layer can again have size $s$. Both terminal layers reach $s$ because
$h^t\ge
n$.

Join them by the rectangle property. Following parents and the reserved two steps at both ends gives a
simple directed cycle of length $2+t+1+(t+1)+2=\ell$. Distinct parts and disjoint layers
ensure simplicity. Retire the selected first step on each side for $v$ and all internal
vertices of this path. Protected vertices never occur in a connecting path beyond its
starting seeds. Consequently this procedure constructs all claimed supports without knowing
the cyclic order of
$G$.

\paragraph{Testing on the growing cycle.}

Take the other cycles in a fixed order. Test the designated family against the
\emph{current} large cycle and apply only the first successful patch. Stop if a stage fails.
Record only test outcomes, not the whole updated order. Conditional on all construction data
the original order on $G$ was uniform. For any possible successful history up to the present
stage, let $W_i$ denote the internal sets of its upcoming $K$
trials.

The product of the permutation groups on the $W_i$ acts on the original large cycle by
conjugation, keeping the graph data and the split fixed as data. This is a change of the
hidden order only. It fixes pointwise the support of \emph{every earlier test}, including
failures, so it commutes with all earlier patches. Inductively it conjugates every
intermediate permutation and preserves all test outcomes and first-success choices. The
conditional law is therefore invariant. On the tuple of induced orders in the current large
cycle this action is transitive on the Cartesian product of cyclic orders. All the $W_i$
still lie in that cycle. Hence these orders are independent and uniform.

By the single-test calculation, the conditional chance of all tests failing is
$(1-2/\ell)^K\le h^{-6}$. Summing over at most $10h$ stages gives $O(h^{-5})$ failure
including the construction errors. Each success absorbs exactly one cycle, and only the
applied patches cost anything. They change at most $10h\ell\le30h^2/H$ rows, adding at most
$10h\ell r\le C_0h^3/n$ with $C_0=30\cdot10^9$. A successful randomized construction
witnesses existence, so this also bounds failure of existence over $Y$
alone.
\end{proof}

\subsection{Transfer on shrinking windows and in the interior}

Put $h_n=30h^2/(nH)$ and $\delta_n=(2e_n/\kappa)^{1/3}$. Applying Lemma~\ref{prof:patch} to
$\sigma$ gives the gap bound. At the deterministic distance $\delta_n$, \cite[Theorem
1.1]{K} gives $F_n(\delta_n)>e_n$ with probability tending to one since
$n\delta_n^2\to\infty$. Hence on the intersection
$d(\tau_*,\sigma)<\delta_n$.

On this event, simultaneously for all $x$ by the triangle inequality,
\begin{equation}
A_n(x)\ge F_n((x-\delta_n)_+)-e_n. \label{prof:eq2}
\end{equation}
Conversely, for a deterministic quota $y$ apply the lemma to an assignment attaining
$F_n(y)$. Its tour has distance at least $y-\delta_n-h_n$ from $\tau_*$ and excess above
$\tau_*$ at most $F_n(y)+e_n$.
Thus
\begin{equation}
A_n(x)\le F_n(y)+e_n\quad\text{when } x\le y-\delta_n-h_n . \label{prof:eq3}
\end{equation}
These upper comparisons hold jointly for any deterministic list of $O(h)$ quotas with
probability tending to one, by a union bound, not
independence.

For $0<\eta<1/4$ fixed, take $x_j=(1+\eta)^j b_n$ from $j=0$ through the first point at
least $c_n$. There are $O_\eta(h)$ points. Use $y_j=(1+\eta)x_j$ in \eqref{prof:eq3}. For
$b_n\le x\le c_n$, rounding up gives $x\le x_j\le(1+\eta)x$ and $y_j-x\ge\eta
b_n>\delta_n+h_n$ eventually. Also $x-\delta_n\ge(1-\eta)x$. Apply \cite[Theorem 1.1]{K} on
$[(1-\eta)b_n,(1+\eta)^2 c_n]$; the end errors $e_n/b_n^3$ vanish.
Uniformly,
\[
(1-\eta)^3\kappa-o_P(1)
\le A_n(x)/x^3\le (1+\eta)^6\kappa+o_P(1).
\]
Choose $\eta$ sufficiently small for each tolerance before taking $n\to\infty$. This proves the cubic estimate.

For fixed $\epsilon>0$ below one, take a deterministic $O(h)$-point mesh of $[0,1-\epsilon]$ including
both ends with gaps at most $1/h$. At each point use \eqref{prof:eq3} with
$y=x_j+\delta_n+h_n\le1$ eventually. Round up and use \eqref{prof:eq2} for the lower bound.
The error is bounded by $\|F_n-\mathcal F\|_\infty+e_n$ plus the modulus of continuity of
$\mathcal F$ at $1/h+\delta_n+h_n$. This proves uniform interior convergence, and
\eqref{prof:eq2} already gives the lower comparison at
one.

\subsection{Removing the last agreements}

Patch an assignment attaining $F_n(1)$. Its tour costs at most $E(\sigma)+F_n(1)+e_n$ and
agrees with $\tau_*$ on at most $n(h_n+\delta_n)$ rows, since any agreement requires a
changed row of the patch or a difference between $\sigma$ and $\tau_*$. It suffices to find
\emph{one} such tour that can be made disjoint from $\tau_*$ at cost $o_P(1)$. Repair of
every forbidden permutation simultaneously is not needed. The following argument selects
both tours from cheap entries before exposing additional independent
edges.

\paragraph{Determining the two tours from low costs.}

Reveal the array censored at $b=h^4/n$: retain the exact values up to $b$ and a common
symbol above. Write $\mathcal B$ for this information. The following localization uses the
assignment repair of \cite[Section 6.3]{K}, not a claim that assignment repair preserves
tours.

At threshold $r_0=500h/n$, with probability tending to one, after deleting any two
matchings, all sets of size $a\le\lfloor n/4\rfloor+1$ on either side have at least $2a$
neighbors. Indeed, for fixed such vertices and $2a$ opposite vertices, the number of edges
going outside the latter has mean at least $100ah$ for large $n$; the probability of at most
$2a$ is at most $\exp(-100ah/8)$. Sum against $2n^{3a}$. Given any permutation $\rho$,
delete it and any forbidden permutation, and label columns by $\rho$. In this loopless
digraph the sets reachable forwards and backwards from any vertex exceed half the vertices
in $J=\lceil\log_2 n\rceil+1$ steps, by doubling up to the stated threshold. Intersecting a forward ball with a
backward ball gives directed paths of length at most $2J$ between any two vertices. One outgoing
arc and a shortest return therefore give a simple cycle through any specified row of length
at most $2J+1$.

Rotating $\rho$ along it gives an assignment using only allowed new edges at total new cost
at most $a_n=(2J+1)r_0$.
Thus:

\begin{itemize}
\item An assignment attaining $F_n(1)$ has no edge above $a_n$: forbid $\sigma$ and
otherwise strictly improve. The same holds for $\sigma$ itself by unrestricted
optimality.
\item No row of $\tau_*$ costs more than $a_n+e_n$ on the gap event. Otherwise the rotation
would give an \emph{assignment} strictly cheaper than
$\sigma$.
\end{itemize}
Eventually $b>\max(r,a_n+e_n)$. Among tours using only revealed edges select a cheapest one
$B$. Among such tours agreeing with $B$ on at most $k_n=\lceil n(h_n+\delta_n)\rceil$ rows
select a cheapest one $T$. Use fixed defaults if either set is empty. With probability
tending to one, $B=\tau_*$ and $E(T)\le E(\sigma)+F_n(1)+e_n$: the patched assignment above
is an eligible witness, since all retained and inserted edges are revealed. Although this
justification uses events involving $Y$, \emph{the selection rules use only $\mathcal B$}.
We will not condition the residual costs on the correctness of these
selections.

\subsubsection*{An ordered five-edge repair}

\begin{lemma}\label{prof:repair} Let $T$ be a tour and $B$ a forbidden permutation, both
measurable functions of $\mathcal B$. Let $k$ count their agreements. With probability
tending to one, if $k\le k_n=O(n^{2/3}h)$ then there exists a tour avoiding $B$ of cost at
most
\[
E(T)+5k(b+u),\qquad u=n^{-7/10}.
\]
This is an $o(1)$ increase.
\end{lemma}
\begin{proof}
The exchange must keep a single tour and avoid $B$. The bound on conditional failure will be
uniform for each selected pair on a good censored array; it is not a simultaneous assertion
over pairs chosen after looking at higher
costs.

With probability tending to one every rectangle of at least $n/20$ rows and $n/20$ columns
contains more than $n$ revealed entries. Indeed the binomial mean is $\Omega(nh^4)$, so a
lower tail bound beats $4^n$. This $\mathcal B$-measurable event leaves a revealed edge in
every such rectangle even after removing
$B$.

Fix any censored array satisfying this property, and any selected pair with the stated
bound. Conditional on $\mathcal B$, put a mark on each unrevealed cell if its cost is at
most $b+u$. By memorylessness the marks are independent Bernoulli with parameter
$p=1-e^{-u}$. On revealed cells put independent artificial marks with the same parameter.
Thus \emph{every mark guarantees cost at most $b+u$}, and all mark bits are independent
conditional on $\mathcal
B$.

Reserve all initial agreement rows permanently, including after processing, and process them
in label order. No helper may be reserved or previously retired. All available helpers and
unprocessed agreements still have their original $T$-successors. Write $i\to j$ for the cell
$(i,T(j))$, and disregard it if $T(j)=B(i)$. This excludes at most one cell per row and per
column. All unprocessed agreement rows and eligible helpers thus use a fixed indexing of
cells even as the cyclic order changes. In a step for agreement $v$, do the
following.

\begin{enumerate}
\item Starting just after $v$ in the \emph{current} tour, take four successive blocks
$D_1,D_2,D_3,D_4$ of available helpers, each of size $\lfloor n/6\rfloor$, skipping
unavailable vertices. Between $D_2$ and $D_3$ fix a matching of at least $\lfloor
n/12\rfloor$ allowed revealed arcs $y\to z$. Greedy selection works by the rectangle
property applied to the remaining rows and their opposite
$T$-columns.
\item Query the marks $v\to x$ for $x\in D_1$ and $a\to v$ for $a\in D_4$ on allowed cells.
Retain $q_0=\lfloor n^{3/10}/100\rfloor$ marked choices on each side in label order, giving
sets $I,J'$ respectively. Failure to find enough has probability at most $2\exp(-c
n^{3/10})$ for an absolute $c>0$ by
Chernoff.
\item For a matched pair $y\to z$, seek marked allowed arcs $x\to y$ and $z\to a$ with $x\in
I$, $a\in J'$. Each pair succeeds with probability at
least
   \[
   [1-(1-p)^{q_0-1}]^2\ge c' n^{-4/5}.
   \]
   Indeed $(q_0-1)u$ is of order $n^{-2/5}$. Distinct matched pairs use disjoint cells, so
all fail with probability at most $\exp(-c''n^{1/5})$. Take the first success in label order
and retire all of $I,J'$ and the selected
$y,z$.
\item Right multiply the current tour by $\gamma=(v\,x\,y\,z\,a)$. These five vertices occur
in exactly this order along the tour, so the new first return on them is $\gamma^2$, still
one cycle. All five new edges are precisely the allowed cells just witnessed. Thus the tour
loses the agreement at $v$, creates none and adds at most $5(b+u)$ in
cost.
\end{enumerate}
\paragraph{Why the queries are fresh.} Start the transcript with $\mathcal B$; append each
queried cell and its mark, taking all decisions by fixed rules from the transcript so far.
In coordinates $(i,j)$ for the cell $(i,T(j))$, the queries have forms
$(v,x),(a,v),(x,y),(z,a)$. Every queried bit in this step has first or second coordinate in
$\{v\}\cup I\cup J'$: this includes all rejected tests and every failed middle pair. These
indices are permanently unavailable. Given the past, the middle matching is chosen using
only $\mathcal B$ and the current blocks, without probing any new marks. At subsequent steps
both indices of every query avoid these old indices. Within a step the two rounds of mark
queries are disjoint, and the second round is specified by the first and the censored data
and past. Conditioning on the transcript of previously queried bits therefore leaves
precisely product marks on unqueried cells, by induction. This justifies the conditional
tails even though the current order is
adaptive.

The total unavailable count is at most $k_n(1+2q_0+2)=O(n^{29/30}h)=o(n)$, so the blocks
always fit. Summing the tails over at most $k_n$ steps proves the lemma. Random auxiliary
marks can be discarded for the existence
assertion.
\end{proof}

\paragraph{Endpoint and uniformity.}

Apply Lemma~\ref{prof:repair} on the censored arrays with a selected pair meeting the
agreement bound and the rectangle property. Its unconditional failure there tends to zero.
Separately intersect with the high-probability witness and localization events above. There
is no inference that the optimal tour was independent of all costs. As
$k_n(b+u)=O(n^{-1/3}h^5+n^{-1/30}h)=o(1)$, with probability tending to
one
\[
F_n(1-\delta_n)-e_n\ \le\ A_n(1)
\le F_n(1)+e_n+5k_n(b+u).
\]
\cite[Theorem 1.2]{K} and continuity give $A_n(1)\to\mathcal F(1)$ in probability. For
$1-\epsilon\le x\le1$, bracket $A_n(x)$ by $A_n(1-\epsilon)$ and $A_n(1)$. Its absolute
error is at most the larger endpoint error plus $\mathcal F(1)-\mathcal F(1-\epsilon)$. Use
interior convergence for fixed $\epsilon$ and then send $\epsilon$ down to zero. This
completes the proof of
Proposition~\ref{prop:coarse}.

\section{The unlabelled problem and the remaining order}\label{sec:structure}

The rest of the proof needs to resolve costs much smaller than the
unrestricted cost of making a tour. We first set out the information
that can be used without looking at the order of the remaining cities.

\subsection{Clauses and ordinary assignments}
Draw the exponential matrix without city names on its columns, let
$M$ be its minimizing assignment, and name column $M(i)$ by $\pi(i)$,
where $\pi$ is an independent uniform permutation of the rows. This
is the original labelled model by column exchangeability. An
assignment $N$ now has labelled map $\pi M^{-1}N$; right multiplication
always permutes rows. For a cutoff $r$, expose the cycles of $\pi$
of length strictly less than $r$. On each such row set require at
least one omission of the corresponding matches of $M$. Call this
requirement a \emph{clause}. Let $U_r$ be the union of the row sets,
$Q_r$ their constrained optimum, $A_r=E(Q_r)$, and $Z=E(\tau_*)$.
The integer subscript on $A_r$ here denotes a clause cost, whereas
$A_n(x)$ always denotes the tour excess at quota $x$. We use only
cutoffs $r<n$, so every tour satisfies the clauses and $A_r\le Z$.
Order clauses by length, breaking ties uniformly. Prefixes may end
inside a tie.

A \emph{witness} is an omitted match. Banning one witness of a
feasible assignment in each clause gives an ordinary assignment
problem still containing that assignment and enforcing every clause.
In particular a constrained winner is an ordinary winner for its
own witnesses. The converse for arbitrary witnesses is false.

Use the cutoffs, rounded down,
\[
 r_0=\sqrt n/L^{20},\qquad r_b=\sqrt n/L^{12},\qquad
 r_1=\sqrt n/L^{1.23}.
\]
In the sequel $A=A_{r_1}$ and $Q=Q_{r_1}$. Unlike the two exposures
in \cite[\S5]{D}, all the clauses above use the \emph{original}
permutation. For the number $C_j$ of cycles of length $j$,
$\E\prod_j(C_j)_{k_j}\le\prod_j j^{-k_j}$, with falling factorials:
count ordered disjoint cycles, getting equality if they fit. In
particular
\[
 \E |U_r|\le r,\qquad \E |U_r|^2\le 2r^2,\qquad
 \E \exp\Big(\sum_{j\in I}C_j\Big)
 \le \exp\Big((e-1)\sum_{j\in I}1/j\Big).
\]
Given lengths, the sets are uniform disjoint sets independent of
the matrix. Only lengths below the current cutoff need be revealed.

\subsection{Erasure}
If a permutation $\lambda$ is restricted by erasing vertices outside
$V$ from its cycles, write $\lambda[V]$ for the resulting first-return
map. Then $(\lambda\gamma)[V]=\lambda[V]\gamma$ for a right factor
supported in $V$; a cycle entirely outside $V$ is unaffected. The
remaining order on $V=[n]\setminus U_r$, given the exposed cycles, is
uniform conditional on minimum cycle length at least $r$. Call this
law $\nu_{N,r}$, $N=|V|$. For an assignment chosen using only the
unlabelled data and the exposure, its projection is this remaining
order times a known multiplier supported on at most $\Delta(M,N')$
points, where $N'$ is the chosen assignment. Indeed factor out the
remaining order on the left, extended by the identity. Each unchanged
row of $V$ is fixed in the other factor before erasure.

We record two estimates from \cite[\S5 and p.~31]{D}. For $j\ge r$
the probability $p_j$ of minimum length at least $r$ on $j$ points
lies between $1/(2r)$ and $1/r$: use $jp_j=\sum_{i=0}^{j-r}p_i$
with $p_0=1$ and $p_i=0$ for $0<i<r$, and induct. For $\lambda$
of law $\nu_{N,r}$ and fixed $\xi$,
\begin{equation}\label{eq:erase}
 d_{\TV}(\mathcal L(\lambda\xi),\nu_{N,r})
 \le 2r\,|\supp\xi|/(N-1).
\end{equation}
For one transposition the distance is the probability of leaving
the conditioning event, as both measures are uniform on equal-sized
sets. A violation requires splitting a cycle at points less than
$r$ steps apart in one direction. Use symmetry, then telescope a
transposition factorization. We apply this \emph{per selected rule},
never as a simultaneous coupling over all possible assignments.

\subsection{Rectangular tree inputs}\label{sub:tree}
Here and below a fresh array has the full product exponential law.
We state the specific facts used from \cite[\S\S3, 7.1]{D}. Delete
a specified row. Rank the columns by increasing potentials
$0=d_1<\cdots<d_n$, the costs of the corresponding rectangular
optima leaving one column free, minus the least such cost. The gaps
are independent with rates $i(n-i)$. A tree on columns has its edges
labelled bijectively by the remaining rows. Restoring the deleted row
selects a root $J$ by minimizing that row's price plus potential.
Orient towards $J$: each edge row takes its child, the restored row
takes $J$. Changing just the root reverses only the path joining the
two roots.

Write $f(u)=\exp(-\sum_i(u-d_i)_+)$, $a_j=\int_{d_j}^\infty f(u)\,du$,
$w_{ij}=a_{\max(i,j)}$ for $i\ne j$, $D_i=\sum_{j\ne i}w_{ij}$.
Given potentials, the root has law $a_j$. For root $j$ use
independent successors at all other vertices with probabilities
$\Pi_{ik}=w_{ik}/D_i$ off the diagonal, zero on it, conditioned on
reaching $j$. Denote the conditioning probability by $q_j$. The row
labels may be assigned uniformly to the nonroot vertices first.
In the actual tree the row heights $u_i$ have the property that
$Y_{ik}+d_k-u_i$ is zero on the matching and the tree steps to
parents. All other cells, called \emph{jumps}, have conditionally
independent slacks $(d_k-u_i)_++\Exp(1)$ given the tree, labels,
potentials, root and heights. Slacks sum to the assignment excess.
Deleting the jumps of a competitor leaves disjoint paths up the
tree on its moved vertices, including singleton paths.

Let $m=\lfloor n/2\rfloor$. Use the good-potential event of
\cite[\S3.3]{D}, $\sum_{i<m}i(d_{i+1}-d_i)\le1$. It fails with
probability $e^{-\Omega(n)}$; also
$\Pr(d_n>h)\le\exp(-nh/4+O(L))$. On this event
\[
 \sum_j a_j/q_j\le5n,\qquad
 \Pi_{ik}\ge 1/(3n)\quad(k\le m,\ k\ne i).
\]
For the walk allowing steps also at the root, the reversible law
has maximum mass $O(1/n)$ and masses $\Omega(1/n)$ in the lower half
when $d_n\le n^{-4/5}$; then $\operatorname{tr}\Pi^k=O(1)$ for
$k\ge2$ by \cite[\S7.1]{D}. In the independent experiment, prescribed
starts and lengths totalling $h$ steps give simple mutually disjoint
paths with probability at most $2e^{-h^2/(1600n)}$. This collision
bound holds also for one unrestricted walk before repetition: expose
the uniform component on the lower half until the first collision.
For the tree with a specified deleted row, the diameter tail at
$2h$ is at most $e^{-cn}+2n^2 e^{-h^2/(1600n)}$
\cite[pp.~11--12]{D}. Throughout, conditional jump densities are
used on \emph{actual trees}; only then may a structural estimate drop
the conditioning, paying the root factor once.

\begin{lemma}\label{lem:cheap}
Put $D_*=C\sqrt n\,L$ and $b=10^6 L^2/n$. Use independent fillers
$b+\Exp(1)$ on banned cells. Except with probability $O(n^{-12})$,
simultaneously through $5L+2$ bans, one further deletion changes
at most $D_*$ rows of the optimum. Even avoiding $5L+4$ prescribed
cells, a cycle exchange through any specified row of any matching
costs at most $b/2$ in new entries.
\end{lemma}
\begin{proof}
Use the doubling argument of \cite[p.~13]{D} at $2000L/n$.
Off the stated exception, on either side each set of size
$k\le n/4$ has more than $2k$ neighbors after the deletions:
the mean outside any proposed $2k$-set is at least $500 kL$,
and a binomial lower tail pays for $2n^{3k}$ choices.
Every rectangle with both sides $\lfloor n/4\rfloor$ also retains
an edge, by the same bound. Contract on any matching. Forward and
backward balls reach size $n/4$ in at most $L$ steps, so a nonloop
arc followed by a shortest return gives the required cycle.
In particular no optimum uses a filler. For fixed bans the filled
law has density at most $\exp((5L+2)b)$ against the fresh law.
The diameter tail with a sufficiently large constant pays for
all rows and $\exp(O(L^2))$ choices of bans. Rerooting proves the
claim.
\end{proof}

The same cycle test shows that assignments within $u$ of a filled
minimum have every entry at most $b/2+u$. In particular they avoid
fillers if $u<b/2$. For a larger allowance one may instead take
fillers of height $1+\Exp(1)$; below we distinguish explicitly
between these two uses.

\section{Forgetting the short-cycle repairs}\label{sec:refresh}

The clauses choose their witnesses using the very prices we need again.
We show that one may keep the modified array and forget the witnesses.

Order the original cycles of length less than $r_1$ by increasing length,
breaking ties by independent random order. A prefix may end inside a tie.
Start with the unnamed array and perform the following \emph{refresh}
for each successive row set. In the current array compute, for each
sampled row, the cost increase on prohibiting its current match. Choose
a row of smallest increase (break ties by row index), and overwrite its
matched entry with an independent $b+\operatorname{Exp}(1)$ price.
Keep earlier replacements in place. Write $\mu$ for the fresh product law.

\begin{proposition}\label{prop:refresh}
With probability tending to one the following hold for every prefix.
\begin{enumerate}
\item The ordinary optimum of the current array is the optimum under
the original clauses in that prefix, with the same cost. Before each
refresh the current optimum agrees with $M$ throughout the next set.
Each prefix optimum omits exactly the selected original match in each
processed set and no other original match there.
\item The number of rows changed from $M$ is at most
$C\sqrt n\,L\sqrt w=o(n/r_1)$.
\end{enumerate}
For any prefix specified by the ordered lengths alone, the joint law
of the current array and the lengths is within $o(1)$ in total variation
of $\mu$ times the law of the lengths. The remaining sets in the list
can be included in this comparison as uniform disjoint sets of their
prescribed sizes on all rows, independent of the fresh array given the
lengths. This does not assert independence of the array and the past
sets, or joint freshness of arrays at different times.
\end{proposition}

\subsection{Deletion prices in a fresh array}

Let $c_i$ be the selected price in row $i$, and $g_i$ the increase on
deleting that match. Put $p(s)=\Pr(g_i<s)$ and
$U(s)=\#\{i:g_i<s\}$, distinct from the row union $U_r$.
For $s,x\ge0$,
\begin{equation}\label{rf:haz}
 1-p(s)=e^s\Pr(c_i>s),\qquad
 p(s)\le ns,\qquad \Pr(nc_i>x)\le C e^{-x/2}.
\end{equation}
Also $p(s)\ge cns$ for $s\le 1/n$ and $n$ sufficiently large.
Indeed, raising the winning entry by $s$ on $g_i>s$ is a bijection
up to null sets onto arrays with winning price greater than $s$:
the inverse lowers that winner. The original density is $e^s$ times
the image density.

Use \cite[Proposition~3.10]{K}, writing $V_1>\cdots>V_n$ for the
ranked potentials there. The spacings at $a$ are independent exponentials
of rates $a(n-a)/n$. Given these potentials the scaled selected prices
in rank order are independent, with cumulative hazard at rank $j$
\[
 H_j(x)=\frac1n\sum_k\big[(x+V_k-V_j)_+-(V_k-V_j)_+\big].
\]
A uniform row averages uniformly over ranks. Since
$jx/n\le H_j(x)\le x$, the survival identity gives the upper bound
on $p$ and, using $j\ge n/2$ for the lower bound, also
$p(s)\ge cns$ in the indicated range. For $m=\lceil n/2\rceil$ the
first $m$ terms give $H_j(x)\ge (x-(V_j-V_m)_+)_+/2$. For $j<m$,
\[
 \log\mathbb E e^{(V_j-V_m)/2}
 =\sum_{a=j}^{m-1}-\log\left(1-\frac{n}{2a(n-a)}\right)
 \le \tfrac12\log(n/j)+O(1).
\]
Indeed $n/[a(n-a)]=1/a+1/(n-a)$, with summable squares and bounded
sum of the second terms over this range. Averaging $C\sqrt{n/j}$
proves the last bound of \eqref{rf:haz}.

Uniformly for deterministic $0\le s\le 2b$,
\begin{equation}\label{eq:gapvar}
 \operatorname{Var} U(s)\le C\big(n+np(s)D_*\big).
\end{equation}
First, the count of selected prices in any fixed interval has variance
$O(n)$. Its conditional variance given the potentials is at most $n$.
Changing spacing $a$ by $h$ changes the conditional mean by at most
$4a(n-a)|h|/n$: only ordered pairs across the spacing contribute,
each hazard summand before division by $n$ is one-Lipschitz in the
difference, and there are two endpoints. Efron--Stein and the spacing
variances $n^2/[a(n-a)]^2$ bound the variance of the mean by $O(n)$.

Take distinct uniformly sampled rows $i,j$. Translate the winner in
$i$ on survival as above. The gap in $j$ cannot increase, since its
avoiding optimum gains at most $s$ in cost. A lost survival requires
that in the image $g_j\le s$ and deleting the match of $j$ changes
row $i$: otherwise lowering back preserves both optima. Dropping the
image restrictions and using Lemma~\ref{lem:cheap}, the probability
cost is at most $e^s(p(s)D_* /(n-1)+O(n^{-12}))$. Translating $j$
on its image survival preserves $c_i$. Thus the joint survival differs
from $e^{2s}\Pr(c_i>s,c_j>s)$ by at most this error. Subtract the
product of the marginals by \eqref{rf:haz} and sum over pairs, using the
interval variance bound and $O(n)$ for diagonal terms. This proves
\eqref{eq:gapvar}.

For a cell $e$, write $U_e(s)$ for the count in the minor deleting
its row and column. Then
\begin{equation}\label{rf:minor}
 \mathbb E\left|\frac{U_e(s)}{n-1}-p(s)\right|
 \le C\left(n^{-1/2}+\sqrt{p(s)D_*/n}+D_*/n\right).
\end{equation}
Forcing $e$ gives the minor optimum on the remaining rows. Rerooting
the rectangular tree changes at most $O(D_*)$ rows outside the diameter
exception. Compare the fractions of selected prices above $s$ and apply
\eqref{rf:haz} in both dimensions: the two gap probabilities differ by
$O(D_*/n)$. Apply \eqref{eq:gapvar} in dimension $n-1$ with this
difference absorbed into the last term of \eqref{rf:minor}.

\subsection{The density after one refresh}

Let $\theta_e$ be the best avoiding cost minus the best forced cost
with $e$ priced at zero. It does not depend on the price of $e$.
For a fresh array put
\[
 T(s)=n^{-2}\sum_e e^{-(\theta_e-s)}\mathbf1_{\{\theta_e>s\}} .
\]
Uniformly for $0\le s\le b$,
\begin{equation}\label{rf:density}
 \mathbb E T(s)=p'(s)/n,\qquad
 \mathbb E|T(s)-\mathbb ET(s)|=O(n^{-1/10}).
\end{equation}
Indeed a selected $e$ has gap $\theta_e-Y_e$; integrate the price
$Y_e$ conditional on the others and sum over the $n$ cells of a row.
The threshold has density bounded by $n$: given the array outside its
row, it is a minimum of $n-1$ independently shifted exponentials.
This also justifies differentiation (from the right at zero).

Set $\lambda=n^{-11/10}$ and let $X_e$ indicate that $e$ is selected
with price in $[s,s+\lambda]$. Write $E_e$ for integration in coordinate
$e$ and $D_e=I-E_e$. Then $E_eX_e/\lambda$ approximates
$\mathbf1_{\{\theta_e>s\}}$ in mean absolute error $O(n\lambda+s+\lambda)$,
by separating thresholds inside the interval. Dropping the exponential
in $T$ costs $O(b+n^{-12})$ by Lemma~\ref{lem:cheap}. We have
$\operatorname{Var}\sum_e X_e=O(n)$ by the interval bound. Moreover,
\[
 \left\|\sum_e D_e X_e\right\|_2^2
 \le \sum_{e,f}\|D_f X_e\|_2^2=O(nD_*).
\]
In each inner product project both factors by the commuting orthogonal
projection $D_eD_f$, then bound twice the product by the sum of squares.
For fixed $f$ the sum over $e$ on the right is half the expected number
of changed indicators on resampling $f$. Changes require selection of
$f$ before or after, of probability at most $2/n$. The two optima are
either equal or the forced and avoiding optima at $f$, so at most
$2D_*+1$ indicators change off the diameter exception (even on it at
most $2n$ change). Dividing the norm bound by $n^2\lambda$ gives
$O(n^{-3/20}\sqrt L)$. Apply these estimates to
$\sum_e E_e X_e=\sum_e X_e-\sum_e D_e X_e$ to get \eqref{rf:density}.

Sample $m$ distinct uniform rows independently of the array. Write
$K_m$ for the refresh kernel, with neither the rows nor the selected
cell retained, and put $\ell=H/(nm)$. Both the total variation distance
between $\mu K_m$ and $\mu$ and the probability that the minimum gap
exceeds $\ell/2$ satisfy the following uniform bounds:
\begin{equation}\label{rf:step}
 \begin{array}{c|c|c}
 \text{range}&H&\text{bound}\\ \hline
 1\le m\le r_b & L^2 & o(L^{-2})\\
 r_0\le m\le r_1 & w^2 & o(w^{-a})\text{ for every fixed }a>0 .
 \end{array}
\end{equation}
For $m\ge H$, Chebyshev's inequality using \eqref{rf:haz} and
\eqref{eq:gapvar} gives a fraction at least $cH/m$ of qualifying rows
except with probability
\begin{equation}\label{rf:cap}
 O\left(\frac{m^2}{nH^2}+\frac{mD_*}{nH}\right).
\end{equation}
The conditional miss probability is then at most $e^{-cH}$.
For $\sqrt H\le m<H$ test at $1/(2n)$ instead, giving
$O(D_*/n)+e^{-c\sqrt H}$. For $m<\sqrt H$ use just the first row
and \eqref{rf:haz}. This proves the cap assertion.

Bound the output subdensity on minimum at most $\ell$ relative to
$\mu$. For an overwritten cell $e$, integrate the original price
$\theta_e-s$ with $0<s\le\ell$ and $\theta_e>s$. Its row is sampled
with probability $m/n$. No other sampled row can have minor gap less
than $s$: a cheaper change retaining $e$ would then be available.
This necessary condition, sampling without replacement and the filler
density ratio bounded by $e^b$ give the upper bound
\begin{equation}\label{rf:majorant}
 e^b\frac mn\sum_e\int_0^\ell
 e^{-(\theta_e-s)}\mathbf1_{\{\theta_e>s\}}
 \left(1-\frac{U_e(s)}{n-1}\right)^{m-1}\,ds ,
\end{equation}
where the power is one for $m=1$. The thresholds and minors are
computed in the output; neither sees the replacement price at $e$.

Replacing the fraction by $p(s)$ in \eqref{rf:majorant} costs in
$L^1(\mu)$ at most
\[
 CHm\left(n^{-1/2}+\sqrt{(H/m)D_*/n}+D_*/n\right)
\]
by \eqref{rf:minor} and $p(s)\le ns$. The middle contribution is
$O(L^{-5/2})$ in the first range and $O(w^3 L^{-0.115})$ in the second.
Replacing $T$ by its mean costs $O(Hn^{-1/10})$ by \eqref{rf:density}.
The resulting deterministic bound is
\[
 e^b m\int_0^\ell (1-p(s))^{m-1}\,dp(s)\le e^b .
\]
Integrate the positive part above one and add the discarded mass.
This gives \eqref{rf:step}; control of the mean of the majorant alone
would not suffice.

\subsection{Displacement and iteration}

For a uniform cell $e$ independent of a fresh array, write $M^e$ for
the optimum forced to use it. We claim that for $z\ge0$,
\begin{equation}\label{eq:force}
 \Pr\{\Delta(M,M^e)>z+1\}
 \le C L^2 e^{-c z^2/n}+O(n^{-12}).
\end{equation}
Remove the row of $e$ and use the rectangular representation of
\cite[pp.~10--12]{D}. Given the good ordered potentials
$d_n\le 100L^2/n$, use the reversible successor matrix $\Pi$, root
law $a_j$ and tree probabilities $q_j$ there. In particular
$\max_j a_j/q_j\le C L^2$ by the bounds of \cite[p.~11]{D}
($q_j\ge b_j/n$ in the lower half in that paper's notation,
$q_j\ge j a_j/n$ above). The stationary law $\pi$ has maximum mass
$O(1/n)$ since the degrees are at most one and bounded below in the
lower half.

For a simple path of $k$ steps from the prescribed column to $j$,
with vertex set $S$, its probability given root $j$ equals its
independent successor weight times
\[
 \frac{\det(I-\Pi_{S^c,S^c})}{q_j}.
\]
Indeed the remaining arrows must have no directed cycle; inclusion
and exclusion over disjoint directed cycles gives the determinant.
This determinant is at most $C|S|/n$. For $\pi(S)\le1/2$, test the
killed operator $I-\Pi_{S^c,S^c}$ on the constant function in the
stationary inner product. Its least eigenvalue is at most
$\pi(S)/\pi(S^c)$ by reversibility. All eigenvalues are nonnegative,
and the product of the others is at most $e$ by $\log x\le x-1$,
since the trace equals the dimension. For $\pi(S)>1/2$ use the
probability bound one.

Average over $j$, extracting $\max_j a_j/q_j$. The remaining simple
path weights \emph{summed over endpoints} are bounded by
$2e^{-ck^2/n}$ by the unrestricted walk bound of
Section~\ref{sub:tree} (from \cite[pp.~11--12]{D}). Thus the probability of length $k$ is at most
$CL^2(k+1)e^{-ck^2/n}/n$. Rerooting changes at most $k+1$ rows.
Sum over $k>z$ and pay the exceptional potential probability to obtain
\eqref{eq:force}.

In \eqref{rf:majorant} the old winner is precisely the optimum forced
to use $e$ in the output. Restrict to displacement greater than $z+1$
and bound the integral by $\ell$ times the corresponding forcing
indicator. The probability is therefore at most the cap miss plus
$e^b H$ times the right side of \eqref{eq:force}. At $z=C\sqrt{nw}$
with $C$ sufficiently large this costs $o(L^{-2})$ in the first range
and $o(w^{-a})$ for each fixed $a$ in the second.

With independent successive samples the errors in \eqref{rf:step}
add by contraction. More generally, discard paths failing a specified
test at each step. The resulting substochastic kernels are contractions
in the variation norm, and each fresh-input error increases by at most
the fresh discarded mass in that norm. Telescoping against $\mu$ thus
controls failure anywhere, without conditioning on previous successes.
Only the current array is state. Independent samples of total size $u$
may be replaced by uniform disjoint samples at total cost $O(u^2/n)$,
by conditioning on no cross-collision.

\subsection{One batch: why the greedy choices are simultaneous optima}

Consider a fresh initial array and $q$ uniform disjoint sets of fixed
sizes, independent of the array. Take either $q\le5L$ and all sizes
at most $r_b$, or $q\le Cw$ and all sizes in $[r_0,r_1]$. Use $H$
from the corresponding line of \eqref{rf:step}, and let $u$ be the
total size. Anchor all clauses at the initial optimum of this batch.
We prove that, with probability tending to one, every prefix optimum
omits exactly one initial match in each included set, at the unique
row minimizing the \emph{initial} deletion price there. Before adding
a set the preceding optimum agrees with the initial winner on that set.

Fix a set $S$ of size $m$ in a prefix and denote the other clauses by
$\mathcal R$. The optimum under $\mathcal R$ is an ordinary optimum
after prohibiting one omitted witness per clause: this restricts the
feasible family while retaining its minimizer. It therefore differs
from the initial optimum in at most $qD_*$ rows by Lemma~\ref{lem:cheap}.
Conditional on the array and other sets, $S$ is uniform on the remaining
rows. The probability it meets these changes is at most
$O(mqD_*/n)+O(n^{-12})$.

Let $g_i^{\mathcal R}$ be the increase under $\mathcal R$ on additionally
prohibiting the initial match of $i\in S$, possibly zero. On the grid
of multiples of $h=1/(H^2nm)$ in $[0,\ell]$, $\ell=H/(nm)$, compare
\[
             g_i>x\qquad\text{and}\qquad g_i^{\mathcal R}>x .
\]
The probability of any disagreement for this set and prefix is at most
\begin{equation}\label{rf:mesh}
 O\left(HuD_*/n+(H^3+1)mqD_*/n\right)+O(n^{-9}).
\end{equation}
To see this, raise the price of the initial match of $i$ by $x$.
The unrestricted winner can switch only once, to its deletion optimum.
Over the entire grid, the chance of disturbing another clause's anchor
is at most $m p(\ell)O(uD_*/n)+O(n^{-9})$: for each sampled $i$,
sample the other sets outside $i$ and use the diameter bound on the
single switch. Off this exception, reconstruct $\mathcal R$ from the
unrestricted \emph{image} optimum on the other sets. The two tests
ask whether the unrestricted and constrained image optima, respectively,
still use the translated cell. This follows by comparing the best costs
using and avoiding it, of slopes one and zero. Fixed positive test prices
give no ties almost surely, and at zero use original uniqueness.

For a disagreement the image optima differ at $i$, and in the sum over
possible translated columns only their two columns at $i$ can contribute.
After reconstruction both optima are functions of the image and the
other sets alone. Dropping the remaining image restrictions costs a
density factor $e^x$. Averaging $i$ uniformly outside those sets now
costs $O(qD_*/n)+O(n^{-12})$ by the witness bound in the image.
Summing over $m$ rows and the grid gives \eqref{rf:mesh}.

The minimum initial price in $S$ is at most $\ell/2$ except for the
error in \eqref{rf:step}. Also, except with probability
$O(HmD_*/n)+O(n^{-9})$, no deletion in $S$ of price at most $\ell$
changes another row of $S$: use the same sampling argument with
$m p(\ell)\le H$. On these events, if the second price is within $3h$
of the minimum, its deletion optimum retains the minimizing row's
original cell $e$. In the problem with just the clause for $S$, the
best assignment avoiding $e$ then beats the best using it by between
zero and $3h$. Hold all prices except that of $e$ fixed. On the interval
where $e$ is initially selected the entire initial winner, hence the
clause, is fixed. The two costs have slopes zero and one, so the price
interval in question has length at most $3h$. The exponential density
is bounded by one; summing over $nm$ possible cells costs at most
$3/H^2$ per set, paid only once, and singletons need no comparison.
This argument includes ties: a shared deletion changing both rows
was already excluded.

The grid tests now identify the same unique minimizing row under
$\mathcal R$: two gaps separated by more than $3h$ with the smaller
below $\ell/2$ are separated by a grid point. Each omission in $S$
by the prefix optimum must attain the minimum restricted increase,
since the clause is a union of the single prohibitions. This proves
the asserted pattern. All errors vanish on summing: the grid term
over at most $q^2$ comparisons is $O(L^2 L^6 L L^{-11})$ in the
first range and $O((1+w)^9 L^{-0.23})$ in the second; the separation
cost is $O(q/H^2)$.

In particular the next prefix optimum respects every previously
selected prohibition. Minimizing under these prohibitions and the
next clause therefore gives that optimum. The current winner agrees
with the initial one on the next set, so this minimization is exactly
a refresh: its minimizing row is unique by the omission pattern.
Fillers implement these prohibitions by Lemma~\ref{lem:cheap}.
This proves the claim by induction for the one trajectory, not by
choosing new witnesses separately for different prefixes.

\subsection{Two overlapping batches and the locked prefix}

\begin{proof}[Proof of Proposition~\ref{prop:refresh}]
For lengths in a range $I$, the cycle count $N_I$ satisfies
$\mathbb E e^{N_I}\le\exp((e-1)\sum_{j\in I}1/j)$ by expanding in
factorial moments (disjoint prescribed cycles give the Poisson factorial
moments up to total length $n$, and zero beyond). Thus with probability
tending to one there are at most $4L$ cycles in all and at most $Cw$
in $[r_0,r_1)$ for a sufficiently large constant $C$. In particular
\[
 |U_{r_1}|\le4Lr_0+Cwr_1=o(\sqrt n).
\]
Condition on any such ordered lengths. The sets are uniform disjoint
and independent of the unnamed array. All following errors are uniform
over these lengths.

Run the trajectory through lengths less than $r_0$, obtaining $Y_0$.
By the first range of \eqref{rf:step} and the iteration argument,
$Y_0$ is within $o(1)$ of fresh in total variation and the cumulative
number of changed rows is at most $C\sqrt n L\sqrt w$ with high
probability. Apply the first one-batch result through lengths less
than $r_b$, including the overlap $[r_0,r_b)$. This gives the correct
optima for every prefix up to that point, using precisely the same
early choices, since the algorithm does not depend on its horizon.

For the second batch start at $Y_0$ and process $[r_0,r_1)$.
Given the earlier sets, prices and fillers, these sets are uniform
disjoint on the complement of the earlier sets. Replace them by disjoint
uniform sets on all rows independently of this history. The coupling
cost is $O(|U_{r_1}|^2/n)=o(1)$. Their chance of hitting a row changed
by the early winner is at most
\[
 O(wr_1\sqrt n L\sqrt w/n)+o(1)=o(1).
\]
Thus their anchors agree with those of the initial winner of $Y_0$.
For events involving only $Y_0$, these new sets and future randomness,
forget the early history and replace $Y_0$ by a fresh array at a single
$o(1)$ cost. In particular the second one-batch result applies, as
do the step and displacement estimates. No conditioning on successful
anchor agreement is used.

For each prefix after the first batch let $B$ denote the optimum cost
with the early prohibitions held fixed and the subsequent original
clauses in that prefix imposed. Write $B_r$ at a length cutoff $r$.
The second batch implements these restricted optima. Indeed, even
under the later clauses no optimum can use a filler: choose one omitted
witness per later clause and use the cheap cycle of Lemma~\ref{lem:cheap}
avoiding those witnesses and all filler positions to remove the filler
profitably. Thus the costs agree with those at the original prices
subject to the early prohibitions. At the overlap endpoint
$B_{r_b}=A_{r_b}$ by the first batch comparison. The additional
cumulative displacement is at most $C\sqrt n\,w^{3/2}$ with high
probability by the discarded-kernel argument over $O(w)$ steps.
Likewise all increments at lengths $m\ge r_b$ are at most $w^2/(nm)$
with high probability: the deletion gap is the actual increase since
the replacement implements a prohibition. Consequently for every
prefix beyond the overlap, writing $A$ for its original constrained cost,
\[
 A_{r_b}\le A\le B\le B_{r_1}
 \le A_{r_b}+O(w^3/(nr_b)).
\]

It remains to show that the early prohibitions do not exclude a better
solution. In fact, with high probability every assignment satisfying
the clauses through $r_b$ within $\eta=L^{14}/n^{3/2}$ of $A_{r_b}$
agrees with $Q_{r_b}$ throughout $U_{r_0}$. Fix the independent sets
and vary a single price in those rows. As in \cite[\S12.2]{D}, the initial optimum $M$ has at
most two intervals of constancy, according as it uses or avoids that
cell. On each interval the clauses are fixed. If the cell is absent
from $Q_{r_b}$ but present in a competitor within $\eta$, the best
using cost lies between the best avoiding cost and that cost plus
$\eta$. The slopes give length at most $\eta$ per interval. Summing
over cells costs at most $2n|U_{r_0}|\eta=o(1)$ since
$|U_{r_0}|\le4Lr_0$. This proves the agreement claim, even allowing
cost $B_{r_1}+C't$ for any fixed $C'$, since the excess bound above
plus $C't$ is $o(\eta)$.

Every later original prefix optimum therefore respects the early
prohibitions. Conversely every restricted assignment enforces those
early clauses. Hence $A=B$ and uniqueness identifies the optima.
Agreement on $U_{r_0}$ preserves the early omission pattern, and
the second batch gives the pattern on all subsequent sets.

Finally, at any length-specified prefix the marginal array comparison
follows by telescoping \eqref{rf:step} with independent samples, paying
$O(|U_{r_1}|^2/n)$ once for disjointness. For the joint comparison
one may first resample all future sets on all rows, independently of
the past given lengths, at the same order of cost, then forget the
past sets. The same displacement estimate bounds the chance of hitting
a changed anchor by $o(1)$. Averaging over lengths proves the result.
\end{proof}

\section{Selection costs and the common baseline}\label{sec:selection}

Proposition~\ref{prop:refresh} forgets the old row sets. To keep them
for the graph estimates, first bound the sum of prices, then integrate
backwards. This also permits different witnesses for different competitors.

\subsection{A price budget for the entire list}
Write $\delta_j$ for the increment at a step of the algorithm of
Section~\ref{sec:refresh}, $m_j$ for the current cycle length and
$Y_j=nm_j\delta_j$. In calculations of the step law take $\delta_j$
to be the selected deletion price. This equals the increment on the
simultaneous good event. The following event $\mathcal G$ can be
taken to have probability tending to one:
\begin{align}
 &\#\{\text{steps}\}\le4L,\quad
 \#\{j:m_j<L^2\}=O(w),\quad |U_{r_1}|\le Cwr_1,\nonumber\\
 &\sum_{j:m_j\ge L^2} Y_j\le 10^4 L,\qquad
 0\le \delta_j\le b/2 . \label{eq:budget}
\end{align}
Here include the simultaneous conclusions of Proposition~\ref{prop:refresh}
and Lemma~\ref{lem:cheap}. For every deterministic integer
$L^2\le a\le r_1$ we also have
\begin{equation}\label{eq:budgettail}
 \E[\ind_{\mathcal G}(A-A_a)]\le C/(na).
\end{equation}

To prove this, impose the length bounds from the cycle moments,
including $O(w)$ lengths in $[r_0,r_1)$. For $m=m_j\ge L^2$,
test the matrix before this step at $s=k/(nm)$ for dyadic integers
$1\le k\le m$. For a fresh matrix, except with probability
\[
 O\big(m^2/(nk^2)+mD_*/(nk)\big),
\]
at least a fraction $k/(32m)$ of rows have deletion price below $s$.
Indeed $p(s)\ge ns/8$ for large $n$ by averaging the ranks
$\ge n/2$ in \eqref{rf:haz}'s proof
($1-e^{-ns/2}\ge(1-e^{-1/2})ns$), and use \eqref{eq:gapvar}.
These test errors summed over dyadic $k$ and steps are $o(1)$:
use $m\le r_b$ for the early group and $m\le r_1$ for the $O(w)$
late steps. Transfer the tests to the actual process by the
discarded-kernel comparison of Section~\ref{sec:refresh}; replace
independent samples by disjoint ones at a single $o(1)$ cost.
Include all successful tests in $\mathcal G$.

Conditional on lengths, prices and earlier sets, before revealing the
new set, the previous rows remove at most $Cwr_1=o(n/r_1)$ positions.
Hence on the current tests the conditional probability of $Y_j>u$
for $1\le u\le m$ is at most $e^{-u/128}$ by sampling at the
preceding dyadic integer. This is a conditional bound given the
past, not given $\mathcal G$. Exclude the negligible overshoots of $m$ from $\mathcal G$.
Use $Y_j\wedge m$, zeroed if the tests fail or previous sets cover
more than $Cwr_1$ rows. The conditional exponential moment of this variable at $1/1000$
is at most two by integrating the tail. Successive conditioning gives
the sum bound in \eqref{eq:budget}, since $2^{4L}e^{-10L}=o(1)$.
The conditional first moments are bounded as well. For
\eqref{eq:budgettail} sum the truncated means divided by $nm_j$,
then average the lengths using $\E C_j=1/j$. This explains why a
single event works for all the cutoffs, even though the expectation
bound is marginal.

\subsection{Reverse integration}
For the rest of the proof use a second array of independent
$1+\Exp(1)$ fillers, implementing the very same bans, so that every
$o(1)$ cost window at a filled minimum is visible in the original
matrix. All the statements about ordinary minima used below hold
simultaneously for both choices of fillers by Lemma~\ref{lem:cheap}
and the fixed-list density argument there. Fix lengths and row sets.
A step of a path deletes a selected cell in a specified set of $m$
rows, with exact exclusion increment $\delta$ before filling.
On the event that the new minimum avoids the filler, the old price
lies $\delta$ below the break-even price determined by the other
coordinates. Integrating that old price costs density at most one.
The replacement density relative to fresh is at most $e$.
Thus summing over all $nm$ possible cells gives the following factors
against the fresh law, for any nonnegative test of the new array:
\begin{equation}\label{eq:reverse}
 \begin{array}{c|c}
 \text{weight or restriction per step}&\text{upper factor}\\\hline
 \exp(-nm\delta/1000)&1000e\\
 0\le\delta\le h& enmh .
 \end{array}
\end{equation}
Indeed integrate over $\delta\ge0$ in the first line. Other source
restrictions may be dropped. The bounds iterate by domination of
measures, also for a sum over paths; no conditioning on the identity
of the last cell is involved. One can attach independent fillers
when needed, since on every one of these paths the cells banned
are distinct.

Apply the first line at lengths $\ge L^2$ and the second with
$h=b/2$ at the $O(w)$ smaller lengths of a greedy prefix. On
\eqref{eq:budget} removing the weights costs at most $e^{10L}$.
The factor, including the small lengths, is bounded by
\begin{equation}\label{eq:prefixcharge}
 e^{10L}(1000e)^{4L}\exp(O(w^2))\le n^{100}
\end{equation}
for large $n$. Thus even keeping all exposed sets fixed, the
submeasure of the filled endpoint on these restrictions is dominated
by $n^{100}$ times fresh. More precisely one may retain every path
satisfying the numerical step restrictions and current selection
tests, irrespective of whether it was chosen greedily. When a
cutoff is used, restrictions referring to the unexposed cycles need
not be imposed in this bound. In applications $\mathcal G^c$ is
paid for separately.

\subsection{Two cutoffs around the price of one cycle}\label{sub:band}

At distance $x$ use
\[
 T=nx^2=Lz,\quad D_x=nx,\quad t_x=x^3,\quad
 R_x=\frac{1}{nt_x}=\frac{\sqrt n}{T^{3/2}}.
\]
There are two applications. For the moving window use a geometric
grid of fixed ratio $>1$ in $x$, with $z_{\min}\to\infty$ and
$T\le n^{0.34}$, and set $g=z^{1/4}$. For the local result use
the single point $x=d_0$, so $T=L$, and any $1\ll g\le w$. Take
\[
 a=\max(1,\lfloor R_x/g\rfloor),\qquad
 b'=\lfloor gR_x\rfloor .
\]
Here the prime distinguishes the length from the filler threshold.
In both applications $L^2\ll b'\le r_1$ eventually. For any fixed
$C>0$, the following statements hold with high probability
simultaneously at the required points:
\begin{align}
 A-A_{b'}&\le g^{-1/2}t_x,\qquad A-A_a\le g^2t_x;
 \label{eq:bandprice}\\
 \#\{\text{clauses of lengths in }[a,b')\}&\le k,
 \qquad k=\lceil C_1(1+\log g)\rceil. \label{eq:bandsize}
\end{align}
Moreover, every assignment satisfying the clauses of length $<b'$
and costing at most $A+Ct_x$ agrees with $Q_{b'}$ on $U_a$.

For the first two price bounds use \eqref{eq:budgettail} and Markov,
with errors $O(g^{-1/2})$ and $O(g^{-1})$ on $\mathcal G$.
If $a<L^2$, then $R_x\le 2gL^2$ and $g\gg L^5$ in this range:
indeed $\sqrt n\le 2g L^2 (Lg^4)^{3/2}$. Now
$A-E(M)\le 2Lb=O(L^3/n)=o(g^2t_x)$.
The length ratio is at most $2g^2$, so the cycle moments give
\eqref{eq:bandsize} except with probability $O(g^{-2})$ by increasing
$C_1$. For agreement, work through $A_{b'}+(C+1)t_x$ by
\eqref{eq:bandprice}. Given the independent row sets, apply the two-interval
argument of \cite[\S12.2]{D}: on each price fiber the original
optimum has at most two intervals of
constancy. On each interval the clauses are fixed; any cell not in
the winner but present in an assignment within the allowance costs
at most $(C+1)t_x$ in interval length by the two slopes. Sum over
$n|U_a|$ cells and average. This costs $O(1/g)$ for $a>1$ and
nothing for $a=1$. Each error is summable to $o(1)$ on the grid
since $g$ increases geometrically.

\paragraph{The ordinary problems to test.}
Start from the greedy bans through lengths $<a$. All assignments
just described respect these bans by agreement and
Proposition~\ref{prop:refresh}. At the current ordinary optimum
stop if all the band clauses in $[a,b')$ hold. Otherwise choose
the first violated clause and branch on the deletion of one of
its current matches. Recheck all band clauses after each step.
Each deletion enforces a new clause permanently; there are at most
$k$ steps. An assignment under consideration can be followed by
choosing a match it omits at each step. Every increment on its path
is at most $(g^2+C)t_x$ by \eqref{eq:bandprice}. A terminal ordinary
minimum costs at least $A_{b'}$, because it enforces all the required
clauses. This argument does not replace a competitor's witnesses by
the globally preferred ones in the band.

For estimates retain all endpoints, including intermediate nodes,
using the above numerical length bounds, prefix restrictions of
\eqref{eq:prefixcharge}, and step ceiling $(g^2+C)t_x$. These tests
can be made before seeing the remaining city order. For each
nonnegative test $J$ of a filled matrix, the expected sum over
these nodes given the exposed lists is bounded by
\begin{equation}\label{eq:bandcharge}
 n^{100}\sum_{i=0}^k
  \big[e k b'n(g^2+C)t_x\big]^i\,\E J(Y)
 \ \le\ n^{100}\exp\{O_C((1+\log g)^2)\}\,\E J(Y)
\end{equation}
by \eqref{eq:reverse}; $Y$ on the right is fresh. Use the
restrictions at the nodes, not a conditioning of the fresh law on
their success. No later length information is needed in this
bound. In particular, on the moving grid the log cost of selection
is $o(T)$ and $o(L^3)$, while in the local application the factor
is below $n^{300}$.

\paragraph{Distances on the moving grid.}
With high probability every followed endpoint has its center
(ordinary optimum) within $o(D_x)$ rows of $Q_a$, simultaneously
on the grid. Test each parent's rectangular diameters for every
row at
\[
 C_2\sqrt{n\{L+(1+\log g)^2\}}
\]
using Section~\ref{sub:tree} and \eqref{eq:bandcharge}. The error
is $O(n^{-5})$ per point for sufficiently large $C_2$. The sum
of $k$ such displacement bounds is $o(D_x)$ since
$(1+\log z)^2/\sqrt z\to0$. Also, at all these endpoints the fresh
quota conclusions in Proposition~\ref{prop:rate} of the appendix
hold for any fixed list of test multiples of $x$ and fixed positive
tolerances. Indeed \eqref{eq:bandcharge} times the failure in
\eqref{rate:tail} is summable over $O(L)$ points, by the two
little-oh bounds on the log charge. These comparisons hold for all
the tested centers, not just for a center chosen before seeing the
city order.

\subsection{A fixed ceiling and the local exposure}

\begin{lemma}\label{lem:ceiling}
For an absolute constant $C_*$, with high probability
\[
 A\le Z\le A+C_*t .
\]
\end{lemma}
\begin{proof}
The lower bound is immediate. For the upper bound we use the
\emph{last-stage construction} of \cite[\S10, pp.~37--39]{D},
not its bound relative to a different, two-list minimum. Here is
the match of hypotheses. Condition on the original exposed cycles
below $r_1$. In a fresh array with the prescribed set $U_{r_1}$
of at most $\sqrt n/L^{1.1}$ rows, the two structures used there
exist except with probability at most $n^{-1000}$. These are the
two parity graphs at scale $10^{25}L$ and the auxiliary disjoint
switches of \cite[\S7.6]{D} avoiding their $O(L)$ paths on $O(D)$
vertices. Both avoid the prescribed rows. Existence transfers to
the filled endpoint of the greedy prefix by \eqref{eq:prefixcharge}.
All their costs relative to $Q$ are genuine in the original array.

With high probability no cell of price at most $b$ joins $U_{r_1}$
to $M(U_{r_1})$ off $M$. Indeed the original graph has maximum
degree $O(L^2)$ with high probability; given the matrix and size
of the set, its rows are uniform. The expected number on the
degree event is $O(L^2 r_1^2/n)=o(1)$. A cycle of the labelled $Q$
confined to the exposed rows would therefore be an unchanged
original cycle, contrary to a clause. Its projection has law
within $o(1)$ of $\nu_{n-|U_{r_1}|,r_1}$ by \eqref{eq:erase} and
Proposition~\ref{prop:refresh} whenever the displacement bound holds.
The graph and displacement checks here use no residual order.

For clarity, the conclusion used from \cite[\S10]{D} on this
remaining uniform order is as follows. Auxiliary switches hit the
cycles below $\lfloor\sqrt n/L^{0.3}\rfloor$ one at a time at cost
$o(t)$. After their removal only $o(L)$ main reservoirs are lost.
The remaining main masks of both parities give the hypotheses of the
joining lemma \cite[(12)]{D} on a final projected set of size
$\asymp D$; a successful trial has cost at most $10^{80}t$.
The stated failure is $o(1)$ for this one construction. Right
multiplication and erasure give a tour in the original problem.
We can take $C_*=10^{81}$. None of these switches is required to
preserve a distance competitor; that separate task is treated next.
\end{proof}

\begin{proposition}\label{prop:expose}
For each deterministic $0<u=o(t)$ there is an exposure of original
cycles with union $U$, $D_2=[n]\setminus U$, $|D_2|\sim n$ with
high probability. With high probability all tours through $Z+u$
agree on $U$ and are assignments within $t_0=C_0t$ of the
\emph{same} filled ordinary minimum, $C_0=C_*+2$.
The collection of eligible endpoints can be formed before revealing
the residual order, with expected sum of any nonnegative matrix test
$J$ at most $n^{300}\E J(Y)$ for fresh $Y$. Given the exposure and
cost data, the residual order is uniform with the cutoff as minimum
length restriction. For any fixed tuple agreeing on $U$ its projected
base is this order times a known permutation; the others are obtained
by right multipliers fixing $U$.
\end{proposition}
\begin{proof}
In the local application of Section~\ref{sub:band} take
$g=\min(w,\sqrt{t/u})$, so $g\to\infty$ and $gu/t\to0$. Expose the list below
$b'$, $U=U_{b'}$. Keep the endpoints from \eqref{eq:bandcharge};
take an empty collection when a required exposed length bound fails.
By Lemma~\ref{lem:ceiling} and \eqref{eq:bandprice} the stated tours
can be followed to terminal nodes at the stated allowance.

For agreement on \emph{all} of $U$, generate the full original
permutation $\pi$ independently of the unnamed prices. With $\pi$
fixed, on each of the two intervals of a cell price on which $M$
is constant, the naming of the columns is fixed. Thus the family
of tours in unnamed coordinates is fixed. The two-slope bound for
new cells on $U$ costs at most $2n\E|U|u=O(gu/t)=o(1)$.
Consequently any branch followed by the winner is also respected by
every such tour. They avoid its fillers and have the same costs.
The last statements follow by erasure. The common endpoint itself
may depend on the residual order. We use agreement and the ceiling
as events of high probability, never as conditions on that order.
\end{proof}

\section{Completing a distance competitor}\label{sec:switches}

The cheapest tour under a distance constraint need not come from
the cheapest assignment under the clauses. We must be able to
complete a \emph{second} assignment without spending its excess
again. The following construction uses short pieces of a long path
of reservoirs. Different groups will have disjoint supports.
Within a group it suffices to control the second moment up to a
constant, so the correlations need not be evaluated exactly.

Use the moving grid of Section~\ref{sub:band} and set
\[
 r=\min\{r_1,\lfloor\sqrt{n/T}\,z^{-1/8}\rfloor\},\qquad F=U_r .
\]
In particular $b'\le r$ eventually. Use the ordinary problem at
$Q_r$ with its greedy bans and height-one shifted fillers.
A \emph{switch} at an assignment is a cyclic permutation of its
rows, acting on the right. Switch sizes below count vertices.

\begin{proposition}\label{prop:complete}
At each grid point let $N$ be an assignment in this ordinary
problem chosen using only the prices, fillers and exposed cycles
below $r$. On the bounds
\[
 E(N)-A_r\le C_1t_x,\qquad \Delta(N,Q_r)\le C_1 D_x,
\]
with $N$ avoiding the bans, a tour $N^+$ exists with
\[
 E(N^+)\le E(N)+o(t_x),\qquad \Delta(N^+,N)=o(D_x).
\]
Here the probability of any failure on the grid tends to zero
for each fixed $C_1$ and each fixed number of such rules per point.
\end{proposition}

\subsection{Reservoirs away from a prescribed path record}\label{sub:reservoir}
We work first in a fresh array, with $F$ prescribed of size at most
$\sqrt n$. The needed variations of \cite[\S7]{D} concern the
range of scales and the exclusion of a selected competitor. We
give the details because the original polylogarithmic range does not
cover this grid.

Take an integer scale $P$ with $L\le P\le n^{0.49}$ and let
$H_P=\lfloor c_0\sqrt{n/P}\rfloor$ for a sufficiently small absolute
$c_0>0$. Work on the good potentials of Section~\ref{sub:tree},
with $d_n\le n^{-4/5}$. In the independent successor experiment
at a fixed root, preassign the row labels and open a specified
list of upward paths by starting vertices and lengths, querying
only their steps, reusing already read successors. Ignore unrealizable
specifications. Forbid their full vertex union, the root and $F$ in
these coordinates. Suppose their combined size is $o(PH_P)$.
Unqueried successors are still independent.

Except with probability $e^{-\Omega(P)}$ there are at least $c_1P$
disjoint regions, called reservoirs, with the following data:
\begin{itemize}
\item $\Omega(n/P)$ entries of rank at most $\lfloor n/4\rfloor$
and $\Omega(H_P)$ exits of each of two colors, of ranks between
$\lfloor n/4\rfloor+1$ and $\lfloor n/2\rfloor$;
\item an upward path from each entry to each exit in its reservoir,
with a common interval of $H_P$ vertices. Its number of vertices
is between $H_P$ and $4H_P$ and has the parity specified by the exit.
\end{itemize}
All these paths avoid the forbidden set.

Indeed start $10P$ spine tests, then $P$ entry tests, independently
sampling starting ranks uniformly in the first quarter. An
unrestricted walk from this law has point masses at most $C/n$
at every time by domination by stationarity. A hit to the initial
exclusion within $4H_P$ steps therefore costs $o(1)$ per test.
Hitting the sites of earlier tests costs $O(PH_P^2/n)$ per test,
retaining all sites queried. Repeats during a test cost
$O(H_P^2/n)$ by summing $C\operatorname{tr}(\Pi^k)/n$ over pairs
of times at separation $k$. Until the first hit or repeat the
unrestricted walk and the revealed path agree. By minorization,
except with probability $O(e^{-cH_P})$ per unrestricted walk,
a positive fraction of the first $H_P$ positions have middle rank,
as do positive fractions of both parities of positions in
$[2H_P,3H_P)$, numbering from zero. Thus the conditional chance
of a good disjoint spine of $4H_P$ vertices is at least $1/2$.
A binomial lower tail gives $P$ successes with the claimed reliability.

Credit a previously uncredited spine on a first hit to its initial
$H_P$ positions within $H_P$ steps in an entry test, avoiding all
previous sites up to that hit. Until half are credited there are
$\Omega(PH_P)$ available middle ranks. Survival to each attempted
step has probability bounded below as above, then the transition
to each available rank has probability at least $1/(3n)$.
The disjoint first-hit events give conditional probability
$\Omega(PH_P^2/n)$ of a credit. A fixed $\delta P$ spines therefore
get credits except with exponentially small probability.
Separately, given the successor graph and the spine stage, the
entry starts are independent. Define each basin by first hit to
the spine union in the required initial portion and time, avoiding
the initial exclusions. Basins smaller than $\delta n/(100P)$ occupy
at most $\delta n/100$ sites. A binomial upper tail bounds the
chance of $\delta P/2$ starts there by $e^{-\Omega(P)}$, without
conditioning on the credits. Each credit certifies membership.
Paths from different basins are disjoint up to their first hits.
Exclude starts already on spines if making the first-hit test at
time zero; credits counted above start off the spines. Retain
the larger parity class of the entry distances to position $2H_P$.
Positions $H_P$ through $2H_P-1$ form the common interval, and
middle ranks in $[2H_P,3H_P)$ give both exit colors.

On the actual tree a chord from an exit to an entry of a different
reservoir is nontight and has unshifted exponential slack: the
target potential is lower than the exit potential, and the parent
continues on the same spine. The chord cell families for different
ordered pairs and departure colors are disjoint. Conditional on
the structure and heights they are independent. We use these facts
only after tree conditioning; the preceding uniform exploratory
bound is integrated before division by the tree probabilities.

\subsection{Grouping the paths}\label{sub:groups}
Use
\[
 \begin{gathered}
 f=1+\log z,\qquad R=\lceil Tz^{1/5}\rceil,\qquad
 G=\lceil z^{3/5}/f\rceil,\\
 M'=\lfloor c_2 R/G^2\rfloor\asymp L f^2,\qquad
 H=H_R,\qquad a_0=C_2/(nH)
 \end{gathered}
\]
with small $c_2$ and large $C_2$. In particular $M'/L\to\infty$
but $M'=O(L^3)$ even at the high end. First reserve the paths of a
candidate $N$ relative to the ordinary minimum in the fresh tree.
They occupy at most $C_1D_x=o(RH)$ vertices. Apply
Section~\ref{sub:reservoir} at $P=R$ and split the entries of each
retained reservoir into two halves.

\paragraph{A long path.}
For every ordered pair of different reservoirs test chords leaving
even exits and arriving at first-half entries, at threshold $a_0$.
Arc probabilities are at least $1-e^{-cC_2/R}$. Except with probability
$e^{-\Omega(R)}$, every two disjoint sets of $\lfloor m/100\rfloor$
reservoirs among the $m=\lfloor c_1R\rfloor$ retained ones are joined
in the specified direction. Use $4^m$ times the empty rectangle
bound and choose $C_2$ large. Depth-first search gives a simple
directed path of at least $m/2$ reservoirs: when the finished set
first reaches $\lfloor m/100\rfloor$, no arc runs from it to the
unvisited set, so the search stack has the required size.
Fix the path and one chord per step using only these tests.

\paragraph{Strings and closing arcs.}
Break the path into strings of $G$ consecutive reservoirs; allocate
$M'$ strings to each of $G$ groups, discarding surplus. In a string
enter in its first third, follow the fixed path and leave in its last
third. The traversal has $\Theta(GH)$ vertices. Its last departure
determines parity since every intermediate departure is even.
For two different strings of the same group, test closing chords from
the first string's last-third exits of a prescribed color to the
second string's first-third \emph{second-half} entries, at threshold
$Ga_0$. The disjoint test sets have at least $c G^2 Hn/R$ cells
each. Thus absence of an arc has probability at most
$\exp(-c C_2G^3/R)\le\exp(-c'G/M')$, independently for the two
colors and ordered pairs given the first tests and structure.
Here $M'\ge c_2R/(2G^2)$ eventually. Keep one chord per retained arc.

If $G\le M'$, thin independently to probability $c_3G/M'$ with
small fixed $c_3>0$; otherwise use all arcs. A group is good when
both colors join every two disjoint ordered sets of
$\lfloor M'/100\rfloor$ strings and in total there are at most
$C_3GM'$ arcs. The error is $e^{-\Omega(GM')}$ by the rectangle
bound and a binomial upper tail; for $G>M'$ use the unthinned
absence bound and $2(M')^2\le2GM'$. With probability at least
$1-2^G e^{-\Omega(G^2M')}$ at least half the groups are good.
This is why the closing threshold is $G$ times the internal one.
It buys exponential accuracy in $R$, although a trial uses only
one group.

Discard all bad groups. Include in $W$ the surviving spines and
entry paths for both within-string and closing chords. The cap gives
$O(G^2M')=O(R)$
upward paths on $O(RH)$ vertices. The portions belonging to distinct
strings are disjoint. Auxiliary randomness above proves existence;
we can fix a witness by finite deterministic order.

\paragraph{The selection of $N$.}
The failure bound for the main construction for \emph{any} candidate
meeting the two bounds in Proposition~\ref{prop:complete}, on the
good potentials, is
\begin{equation}\label{eq:mainfail}
 C n e^{-cR}\sum_{j\ge0}\frac{(C nD_xt_x)^j}{(j!)^2}
 \ \le\ Cn\exp(-cR+C'T).
\end{equation}
In fact $j$ jumps leave $j$ disjoint paths, with at most
$n^j\binom{\lfloor C_1D_x\rfloor}{j}$ ordered specifications of
starts and positive vertex lengths. At most $j!$ wirings cancel
the $j!$ orderings. For each genuine list of jumps, conditional on
the actual tree and heights, the cost test contributes at most
$(C_1t_x)^j/j!$ by the simplex volume. This multiplies the chord
failure bound since all chord tests are off the candidate rows.
It also multiplies the structural failure bound: first use the
uniform cost bound on actual trees, then discard tree conditioning
in the structural sum at cost $5n$, using the exposed record
argument above. Include the empty record, and use $nD_xt_x=T^2$.
The same sum without the failure factor, above $j>C_4T$, gives
an error $e^{-C_5T}$ for arbitrarily large fixed $C_5$ by increasing
$C_4$.

\paragraph{A second, disjoint supply.}
Put $P=\lceil L^{2.62}z^{1.4}\rceil$ and $v_0=\log T$.
Here $R,P\le n^{0.49}$ eventually, $P/(RL)\to\infty$ and
$\log P\asymp v_0$. We require switches avoiding $F$, the candidate
paths and $W$. Use Section~\ref{sub:reservoir} at scale $P$:
the additional exclusion has $O(\sqrt{nR})=o(PH_P)$ vertices.
For any fixed specification of $O(R)$ upward paths of this size,
use even exits at threshold $C/(nH_P)$ and thin to independent arc
probability $D_0/m_0$ on $m_0\asymp P$ reservoirs for a sufficiently
large fixed $D_0$. The disjoint-cycle argument of
\cite[\S7.5]{D} gives $\Theta(P/\log P)$ disjoint directed cycles
of lengths $\asymp\log P$ outside error $e^{-\Omega(P)}$. To recall
the estimate, the same rectangle property implies by pruning and
doubling a cycle of length $O(\log m_0)$ in every induced half.
For $h=\lfloor\log m_0/(10\log(D_0+1))\rfloor$ and
$k=\lceil m_0/(4h)\rceil$, the expected number of disjoint families
of $k$ cycles shorter than $h$ is at most $(m_0^{1/5})^k/k!$.
Thus in greedy removal through half the vertices a positive
fraction lies in cycles of logarithmic length.

Now union over at most $\exp(O(RL))$ specifications by starts
and lengths, allowing intersections, paying the $5n$ structural
factor. This gives the supply simultaneously even for paths chosen
using chord values, as in \cite[\S7.6]{D}. The auxiliary switches
have size $O(v_0\sqrt{n/P})$, individual cost $O(v_0\sqrt P/n^{3/2})$
and common intervals of total size $\Omega(\sqrt{nP})$.

Including the potential exception $O(e^{-c n^{1/10}})$, all the
preceding fresh errors pay for \eqref{eq:prefixcharge} and the grid.
Here $F$ was fixed by the exposed sets. The witness at $Q_r$ is
therefore valid in the filled problem, and all switches have the
same increments at $Q_r$ and at $N$ in original prices: they avoid
$F$ and every row on which those assignments differ.

\subsection{Two projections}
Every entry of $N$ is at most $C(L^2/n+t_x)$ by the cheap-cycle
bound. In the original matrix the maximum degree at this threshold
is $O(L^2+nt_x)$ except with probability $e^{-\Omega(L^2)}$.
As in Lemma~\ref{lem:ceiling}, the probability on the degree event
of any off-matching edge at this threshold from $F$ to $M(F)$ is
\[
 O\big((L^2/n+t_x)r^2\big)
 =O\big(\min(L^{-0.46},Lz^{-5/4})+\sqrt{T/n}\,z^{-1/4}\big).
\]
This is summable to $o(1)$: split the minimum at $z=L^2$ and use
$T\le n^{0.34}$. Since the ordinary bans enforce all clauses below
$r$, no cycle of $N$ is confined to $F$.
Erase $F$ and use \eqref{eq:erase} with
Proposition~\ref{prop:refresh}. For the one chosen rule the error
in replacing the projection by a fresh order of minimum length $r$ is
\[
 O\left(\min\{L^{-0.23}\sqrt w,\ L^{1/2}\sqrt w\,z^{-5/8}\}
                  +z^{-1/8}\right).
\]
This too is summable by the same split. The comparison uses only
the checks available before the remaining order; all exceptional
events involving more information are paid for separately.

Let $s_2=\lfloor\sqrt n/L^{0.3}\rfloor$. Expose cycles below $s_2$
of this fresh order and write $U'$ for their union. There are at most
$C v_0$ except with probability $O(T^{-3})$: for
$k=\lceil C v_0\rceil$, the factorial-moment bound before
division by $k!$ is $2(\sum_{r\le i<s_2}1/i)^k$, since $k s_2=o(n)$
and the probability ratio for the remaining girth condition is at
most two. Given lengths the sets are uniform disjoint. Each such
cycle has mean number of hits on the auxiliary intervals at least
\[
 c r\sqrt{P/n}\ \ge\
 c'\min\{L^{0.08}z^{0.7},L^{0.81}z^{0.075}\}.
\]
With summable error every hit count is at least half its mean by
hypergeometric concentration. Given a particular vertex on this
cycle, the probability that another vertex of its switch is anywhere
in $U'$ is $O(v_0^2s_2/\sqrt{nP})$. Sum over possible hits in the
cycle and use Markov at half its mean. Summing also over cycles
costs $O(v_0^3 L^{-1.61}z^{-0.7})$. Hence we can choose one switch
per cycle with just its one hit in the entire union, necessarily
distinct. Their product costs $O(v_0^2\sqrt P/n^{3/2})=o(t_x)$
and moves $O(v_0^2\sqrt{n/P})=o(D_x)$ rows. These limits use
$v_0=w+\log z$.

Discard every string whose portion of $W$ meets $U'$. The expected
number of vertices in $W\cap U'$ given the lengths is
$O(v_0\sqrt R/L^{0.3})=o(GM')$, since $v_0/f=O(1+w)$.
A hypergeometric upper tail bounds the probability of losing over
$GM'/1000$ strings by $e^{-\Omega(GM')}$. Discard groups losing
more than $M'/100$ strings. There remain $J\ge G/3$ good groups
with the rectangle property at its original size. A retained
traversal never uses an erased row.

Each exposed cycle has one departure and none can remain inside
$U'$. After erasure the unexposed order of minimum length $s_2$
factors out on the left; the other factor fixes every remaining
point outside the selected auxiliary switches. By \eqref{eq:erase}
replace the projection by the fresh order $\rho$ at cost
$O(v_0^2 L^{-1.61}z^{-0.7})$. Every error above sums to $o(1)$
because $z$ grows geometrically and $v_0=w+\log z$.

\subsection{A second moment on groups}\label{sub:moment}
In each retained group choose $K=n^2$ subsets of its surviving
strings, called masks. In each mask take one directed cycle
traversing at least $M'/4$ strings for each parity, with all
departures even except possibly the last. We can ensure that
each other mask misses at least $M'/16$ of the traversed strings
for either choice. Indeed independent fair masks contain at least
$M'/3$ survivors except with error $e^{-cM'}$. Depth-first search
as above gives a long path with even departures; join its last
$\lfloor M'/100\rfloor$ vertices to its first as in
\cite[\S7.4]{D}, at either color. A different independent mask
misses the required number except with error $e^{-cM'}$.
Since $M'/L\to\infty$ the union bound gives deterministic choices
before seeing $\rho$. Each resulting trial $\gamma_i$ is one
cycle on $m_i$ rows and has the requested permutation sign by
choosing the appropriate traversal parity. The bounds are
\[
 m_i\asymp M'GH\asymp D f,\qquad
 m_i/D_x=O(f/\sqrt z),\qquad
 O(M'G a_0)/t_x=O(f z^{-3/10}).
\]
The last numerator bounds the cost including all closing chords.

Write $N'$ for the number of remaining points,
$p_e=\Pr(\sgn(\rho)e=(-1)^{N'-1})$ for $e=\pm1$, and
\[
 X=\frac1{JK}\sum_i\frac{m_i}2
           \ind_{\{\rho\gamma_i\ \mathrm{is\ one\ cycle}\}} .
\]
There are $JK$ terms of each sign and $p_++p_-=1$.
The chance that some cycle misses a fixed trial support is at most
\[
 \sum_{j\ge s_2}2e^{-jm_i/N'}/j
     =O(e^{-cL^{0.2}f}).
\]
Use the cycle formula with the girth probability ratio; a full
cycle cannot miss the support. For any fixed multiplier $\xi$
the chance that $\rho\xi$ has more than $L^2$ cycles is at most
$2s_2(N'+1)2^{-L^2}$ by dropping the restriction and using the
unrestricted moment of two to the cycle count. This is an
unconditional exception per term, small even after polynomial
weighting.

For a single trial independently conjugate on its support.
This does not change the integrated success probability by
invariance of $\rho$. Given $\rho$, if every cycle meets the
support, project to the support. On sign compatibility, the
conditional chance of a single cycle after the random conjugation
is $(2+O(n^{-c}))/m_i$ outside the cycle-count exception.
Indeed \cite[\S8]{D} with no anchors gives the result, including
the power error from its summation on p.~29: the small-degree
base is $O((1+L^2)^2/\sqrt{m_i})$ and the middle range is
exponentially small in $\sqrt{m_i}$ up to a polylogarithmic term
in the exponent. Erasing one vertex changes sign and target parity
together. Thus
$\E X=1+O(e^{-cL^{0.2}f}+n^{-c})$.

Opposite signs cannot both work. For two trials of the same sign
$e$ in different groups, independently conjugate on their disjoint
supports. This is a simultaneous conjugation as far as the joint
test is concerned. Given $\rho$, only independent conjugators
remain, with a missed cycle giving probability zero. Their expected
product including both weights is at most
$p_e(1+O(n^{-c}))+O(n^{-8})$. The sign test is shared, not squared.

For different masks of the same sign in a single group use only an
$O(1)$ bound on this weighted product. In each trial mark as private
\emph{only} the whole traversals of strings missed by the other mask.
This leaves $\Omega(m_i)$ private vertices in at most $M'$ intervals,
even when the number of reservoirs per string is polynomial.
Close each maximal private interval with its predecessor as marker;
if the whole cycle is private use that cycle without markers. The
resulting permutation $\beta_i$ on private points and markers gives
$\gamma_i=\xi_i\beta_i$ with $\xi_i$ fixing the private points
pointwise, by comparing preimages. All markers belong to that
trial's support. A uniform conjugator on its private points commutes
with $\xi_i$ and the other trial, and fixes the other markers.
Thus independent private conjugations preserve the integrated
joint test by simultaneous conjugation. Given $\rho$, for each
trial project $\rho\xi_i$ onto its private points and markers,
taking success as impossible if any cycle misses them.
The anchored bound \cite[\S8]{D} applies: every marker maps under
$\beta_i$ to a private point, both cycle counts and the number of
markers are polylogarithmic off the unconditional exception, and
the private size is $\Omega(m_i)\ge n^{0.4}$. Hence each test
has probability $O(1/m_i)$; multiply before integrating. These
arguments do not condition on either product lacking small cycles.

The same-group proportion is $1/J$, and the identical terms
contribute $O(n^2/(JK))=O(1/J)$ even by the trivial weight bound.
We obtain
\[
 \Pr(X=0)\le \E(X-1)^2
 \le C\left(G^{-1}+e^{-cL^{0.2}f}+n^{-c}\right).
\]
This is summable on the grid since $G^{-1}\le fz^{-3/5}$.
Lifting a successful trial through the two projections, with the
auxiliary switches, proves Proposition~\ref{prop:complete}.
\hfill$\square$

\section{The moving window about the actual tour}\label{sec:window}

We prove the upper-window and relative-profile assertions of
Theorem~\ref{thm:window}. Fix $0<\eta<1/10$. In the given window
use a grid of ratio $1+\eta$ starting at $b_n$ through the first
point at or above $\min(c_n,n^{-1/3}L^2)$ if this range is nonempty.
Here $z_{\min}\to\infty$ and $T\le n^{0.34}$ eventually. Higher
quotas are covered by Proposition~\ref{prop:coarse}. Take a fixed
error $\epsilon<\kappa\eta^3/2$ in the assignment tests.

At a grid point use the two shorter cutoffs $a,b'$ of
Section~\ref{sub:band} for lower comparisons and the cutoff $r$
of Proposition~\ref{prop:complete} for the upper construction.
The two distinct roles are important: we do not require all
low-cost tours to use the greedy bans up to $r$. By
Lemma~\ref{lem:ceiling} and \eqref{eq:bandprice},
\[
 A_{b'}\le A_r\le A\le Z\le A_{b'}+o(t_x)
\]
simultaneously, since $t/t_x=z^{-3/2}$. Apply the band construction
to $B=\tau_*$ and $B=Q_r$. Each is feasible for the clauses below
$b'$ and is within $o(t_x)$ of its own terminal ordinary minimum
$M_B$, whose cost is at least $A_{b'}$. By
Proposition~\ref{prop:rate} at quota $\eta x$, both satisfy
$d(B,M_B)<\eta x$ with high probability on the grid.
Both centers are within $o(x)$ of $Q_a$ by the diameter
comparison, so
\[
 d(Q_r,\tau_*)\le2\eta x+o(x).
\]

For \emph{any} tour $B$ at distance at least $x$ from $\tau_*$
and cost at most $A+20t_x$, its own terminal center is within
$o(x)$ of $M_{\tau_*}$. Thus $d(B,M_B)\ge(1-2\eta)x$ eventually.
Applying the lower quota bound in its own problem gives
\[
 A_n(x)\ge [\kappa(1-2\eta)^3-\epsilon-o(1)]t_x;
\]
higher-cost tours satisfy the bound as well. In particular the
common subtraction here is $Z-A_{b'}=o(t_x)$, not the gap
between $Z$ and the unrestricted assignment minimum.

For the upper comparison take an assignment $N$ attaining quota
$(1+4\eta)x$ about $Q_r$ in its own greedy witness problem.
Use Proposition~\ref{prop:rate} with \eqref{eq:prefixcharge},
since $T/L\to\infty$. Simultaneously on the grid its excess is
at most $[\kappa(1+4\eta)^3+\epsilon]t_x$ and it differs from
$Q_r$ in $O(D_x)$ rows. This low-cost assignment avoids the
height-one shifted fillers. The choice uses only the data through
the cutoff $r$, with fixed tie rules. The comparison with the
winning tour, which uses additional information, is not part of
the selection. Proposition~\ref{prop:complete} gives a tour at
distance at least $x$ from $\tau_*$ for all large $n$ on the
good events. As $Z\ge A_r$,
\[
 A_n(x)\le [\kappa(1+4\eta)^3+\epsilon+o(1)]t_x .
\]
By monotonicity, interpolation costs at most a factor $(1+\eta)^3$
in either direction. Let $\eta$ decrease to zero.

Finally, by Proposition~\ref{prop:coarse} choose deterministic
$c'_n\ge b_n$ tending to zero so slowly that
$\|A_n-\mathcal F\|_\infty=o_{\Pr}((c'_n)^3)$.
Above $c'_n$ divide by $\mathcal F(c'_n)\sim\kappa(c'_n)^3$;
below $c'_n$ use the cubic window and the same asymptotic for
$\mathcal F$. This proves the uniform relative conclusion through
the endpoint.

\section{Local sparsity and exclusion near the winner}\label{sec:local}

\begin{proposition}\label{prop:local}
There is a fixed $a>0$ such that for every deterministic positive
$u=o(t)$, with probability tending to one there is no tour $P$ with
\[
  0<\Delta(P,\tau_*)\le aD,\qquad r(P)\le u .
\]
\end{proposition}

We first bound the cost of raising \emph{all} cells available to close
competitors. A cell used at distance $k$ needs a price increase of order
$u/k$; if several competitors use it we pay only the largest increase.
Two distinct sparsity estimates will control this sum. At very short
distances we bound the number of assignments, even before testing for
tours. At larger distances we bound how often a new tour can introduce
many new rows.

\subsection{Counting in a fresh matrix}

Call an assignment cheap if its excess over the assignment minimum is
at most $t_0=C_0t$ as in Proposition~\ref{prop:expose}. Put
$m=\lceil n^{0.45}\rceil$. All constants below may depend on $C_0$.

\begin{lemma}\label{loc:count}
There are constants $C_1,C_2,C_3,C_4$ such that for each fixed positive
integer $q$ one can choose $a>0$ and an event $G$ for a fresh matrix,
with $\Pr(G^c)=o(n^{-302})$, as follows.
On $G$, every cheap assignment has at most $C_1L$ nontight cells,
moves at most $C_1D$ rows from the minimum, and its moved vertices
together with their ancestors number at most $C_2D$.
It has at most $C_3$ cheap assignments within distance $m$.
If $F_q$ counts ordered cheap tuples $N_0,\ldots,N_q$, repetitions
allowed, with $\Delta(N_i,N_0)\le aD$ for all $i$, then
\[
                 \mathbb E[\mathbf 1_G F_q]\le e^{(C_4+1)L}.
\]
In particular $C_4$ does not depend on $q$.
\end{lemma}

\begin{proof}
Use the rectangular tree with a fixed row set aside, identifying rows
with their matched columns at the minimum. The tight cells are identities
and parent steps. In bipartite coordinates they subdivide the column
tree by a row on each edge and attach the set-aside row at the root.
Call each other cell a \emph{jump}. An assignment is determined by its
jump set $J(N)$: two completions would have an alternating cycle of
tight edges. Its nontrivial cycles consist of disjoint upward paths
(climbs) separated by jumps. A climb starts at a jump head, ends at a
jump tail and can have just one vertex.

We detail the order of integration. Impose the good potential estimates
of \cite[\S\S3,7.1]{D}, including maximum ordered potential at most
$100L^2/n$; the exception is smaller than every inverse power of $n$.
On an actual tree, conditional on the tree and heights, $j$ distinct
jumps of a single cheap assignment cost at most $t_0^j/j!$ in probability:
their nonnegative slacks sum to at most $t_0$ and have independent
densities bounded by one. In a tuple use this bound for the jumps
\emph{first appearing} at each step. These lists are disjoint.
Only after this integration do we bound the structural count in the
independent successor experiment, charging the root factor at most $5n$
once for the whole tuple. All enumerations below sum over proposed
records, not over choices conditioned on earlier assignments being cheap.

Here are two useful bounds before tree conditioning. Write $\Pi$ for
the successor kernel, extended also to the root for walk estimates.
Each entry is at most $CL^2/n$: in the lower half of the ranks the
denominator in the formula of \cite[\S3.3]{D} is bounded below and the
numerator is at most the maximum potential plus $1/n$; in the upper
half the bound in row $i$ is $1/(i-1)$. From a \emph{uniform} start,
at any deterministic time the mass at any vertex is at most $C/n$.
Indeed the stationary masses are $O(1/n)$ everywhere and
$\Omega(1/n)$ in the lower half by \cite[\S7.1]{D}. The initial
lower-half submeasure is dominated by a constant times stationarity.
From the upper half the chance of entering the lower half is bounded
below by a constant $c>0$. The mass first entering at time $h\ge1$
is thus dominated by $C(1-c)^{h-1}$ times stationarity, and the mass
still outside at time $h$ is at most $C(1-c)^{h-1}/n$ per vertex.
Sum over entrance times. Consequently a run from a uniform start
required to hit a given exposed set $S$ for the first time at a
specified step costs at most $C|S|/n$ if we reject other collisions:
until a collision or hit it uses fresh successors.

\paragraph{The first assignment.}
For $j\ge1$ jumps and $k$ moved vertices, choose ordered starting
points and positive climb lengths. The $j!$ orders cancel the upper
bound $j!$ for wiring tails to heads. Using the disjoint-path estimate
of \cite[\S3.3]{D} in the count of \cite[\S3.4, (2)]{D}, we obtain
before the common root factor
\begin{equation}\label{loc:first}
 2e^{-c(k-j)^2/n}\binom{k-1}{j-1}\frac{(nt_0)^j}{j!}.
\end{equation}
Include the identity separately. Reserve half the Gaussian exponent
and bound the rest by $e^{Cj-\lambda(k-j)}$, $\lambda=\sqrt{j/n}$,
by completing the square. Summing over the $j$ lengths gives
$(1-e^{-\lambda})^{-j}\le(C\sqrt{n/j})^j$. Hence the sum for a given
$j$ is at most $2(CL^{3/2}/j^{3/2})^j$. Its sum over $j$ is $e^{O(L)}$
(the logarithm of the summand is $O(L)$ up to a large multiple of $L$,
then the tail is geometric). Fix $C_4$ to bound this first count,
including the identity and root factor, by $e^{C_4L}$. A sufficiently
large jump cutoff proportional to $L$ makes its tail $o(n^{-304})$;
then the reserved Gaussian gives the same bound for the tail beyond
a sufficiently large multiple of $D$. Take $C_1$ to cover both.

For related ancestor and displacement bounds see also
\cite[Lemma~10 and Proposition~12]{DE}. Extend the exposed climbs
to the root, launching from their ends and
stopping on hitting the root or any already exposed vertex, rejecting
cycles. The root is included from the outset. There are at most $j$
launches. If $b=\lceil A D\rceil$ fresh queries are made, at most $j$
of them have hit the exposed set. In the first half at least $c'b$
draws are in the lower half of the ranks except with probability
$e^{-\Omega(b)}$, by the uniform lower-half minorization of
\cite[\S3.3]{D} and binomial comparison (pad with dummy trials after
stopping). All but at most $j$ of these draws give distinct new
vertices. Thus in the second half each fresh query has probability
at least $c''b/n$ of hitting those ranks already seen, by the same
minorization. Pad with hits after stopping. For $A$ large enough the
binomial mean exceeds $2C_1L$, and the chance of reaching $b$ queries
with at most $j$ hits is bounded by
$e^{-\Omega(b)}+e^{-\Omega(b^2/n)}$. This is uniform in the climb
record: only its tight steps need be inspected, dropping tests on the
jump tails after slack integration. Increasing $A$ pays for the first
count and leaves $o(n^{-304})$. Take $C_2>C_1+A+2$.

\paragraph{Extending a record.}
Expose the ancestor closure $S$ of the moved vertices so far, including
the root. With at most $q$ previous assignments we can restrict to
$|S|\le K_qD$ for fixed $K_q$. Only vertices in $S$ have had their
successors inspected. Fix which old jumps the next assignment keeps.
If it is within $M$ rows of $N_0$, it moves at most $M$ vertices
outside $S$, since $N_0$ fixes those vertices.

Order the $j$ new jump heads. Sum over them as independent uniform
starts with multiplier $n^j$, rejecting invalid choices. Suppose $b$
are in $S$. Each of the $j-b$ others starts a run outside $S$ ending
at a jump tail or just before a tight step into $S$. Their positive
outside lengths have sum at most $M$, hence at most
$\binom{M}{j-b}$ choices for integer $M$. Let $f$ runs enter $S$.
There is no tight exit from $S$ and old jumps have both ends there.
Thus the $j-b-f$ nonentering runs prescribe all outside tails, leaving
a single \emph{unordered} subset of $b+f$ new tails in $S$.

For fixed types and lengths expose starts only when needed, rejecting
intersections outside $S$. The in-set starts and prescribed hits cost
at most $(C|S|/n)^{b+f}$ by the walk bound. Multiply by
$\binom{|S|}{b+f}$ for the tails. Wiring costs at most $j!$, canceled
by the ordering of distinct heads. The slack factorial remains.
Absorbing the at most $3^j$ type choices, the extension factor before
choosing retained jumps is at most
\begin{equation}\label{loc:extension}
 \frac{(Cnt_0)^j}{j!}
 \sum_{\substack{b,f\ge0\\ b+f\le j}}
 \binom{M}{j-b}\frac{(CK_q^2L)^{b+f}}{(b+f)!}.
\end{equation}
For iteration, continue unqueried ends to the old closure or already
explored paths, rejecting cycles and oversize closures. This adds mass
at most one. The new record contains every moved vertex: outside the
old closure all movement was in the enumerated runs. The prescribed
jumps and tight edges there and in the closure suffice to check a
completion, using the identity elsewhere. This explains why no
condition on the remaining successor map is required.

\paragraph{A fixed small fraction of $D$.}
Set $M=\lfloor aD\rfloor$, $0<a\le1$. For $p=j-b$, the prefactor
times the binomial in \eqref{loc:extension} is bounded by
\[
  \frac{(Cnt_0 M)^p}{(p!)^2}\frac{(Cnt_0)^b}{b!},
  \qquad nt_0M\le C_0aL^2,\qquad nt_0=n^{-1/2+o(1)}.
\]
These two series sum in product to at most
$\exp(C\sqrt a L+o(1))$, using $\sum x^p/(p!)^2\le e^{2\sqrt x}$.
First count pairs. For fixed small $\theta>0$, the tail $j\ge\theta L$
has either $b\ge\theta L/2$, giving a superpolynomial saving, or
$p\ge\theta L/2$, where the first factor is at most
$(C'a/\theta^2)^p$. Choosing $a$ small enough pays for the full
inside sum $e^{CK_1^2L}$, the $2^{C_1L}$ old subsets and the first
count, leaving $o(n^{-304})$. Interchange the pair to bound losses
too.

Now count tuples subject to these pair bounds relative to $N_0$.
At most $\theta L$ base jumps are omitted and at most $\theta L$
previously seen nonbase jumps are kept. The logarithm of the number
of choices from $O_q(L)$ jumps is at most
$O_q(\theta\log(e/\theta))L+o(L)$ by the binomial bound.
Also $b+f\le j\le\theta L$, so the same logarithmic bound holds for
the truncated inside sum by $i!\ge(i/e)^i$. Choose $q$ first, then
$\theta$ small, then $a$ small enough for both the pair test and
the length series, so the total extra log count for $q$ extensions
is at most $L$. This proves the expectation bound with the indicated
restrictions imposed on records, hence also with the good matrix
indicator.

\paragraph{The ball of radius $m$: gains.}
For $M=m$, \eqref{loc:extension} is at most $n^{-0.04j}$ for
$1\le j\le C_1L$ and any fixed number of preceding records. Indeed
$\binom{m}{j-b}\le m^j$, the remaining sum apart from this binomial
is at most $(C_qL)^j$, and $nt_0m=n^{-0.05+o(1)}$. For pairs, even
after paying for all old subsets and the first count, a sufficiently
large fixed $b_0$ bounds gains and losses by $b_0$ in both orientations
outside probability $o(n^{-304})$.

Fix a base $N$. If more than $b_0h$ distinct jumps outside $J(N)$
occur among its cheap neighbors, one can choose $h$ neighbors in
succession each adding a previously unseen jump. For fixed $h$ the
retained subsets at each step cost only $L^{O_{h,b_0}(1)}$, since
at most $b_0$ base jumps are omitted and at most $b_0$ nonbase jumps
retained. Summing the geometric bound over $j\ge1$, the expected
number of such records, including all bases, is at most
$e^{C_4L+o(L)}n^{-0.04h}$. Fix $h$ sufficiently large to make this
$o(n^{-304})$.

\paragraph{The ball of radius $m$: losses.}
The pair bound alone does not bound the union of lost jumps.
We show that, simultaneously for every cheap $N$, only boundedly many
of its climbs are of either of these kinds:
\begin{enumerate}
\item climbs with at most $10m$ vertices;
\item longer climbs whose first $3m$ vertices can be reached in at
most $2m$ parent steps from some jump tail of $N$.
\end{enumerate}
For the first test mark $b$ short climbs among $j$ in the first
count. The length choices are at most
$\binom jb(10m)^b(C_1D)^{j-b}/(j-b)!$ by the total length bound.
Dropping the collision test and summing gives at most
\[
 5n\,\frac{(10mnt_0)^b}{b!}
       \sum_{\ell\ge0}\frac{(C_1Dnt_0)^\ell}{(\ell!)^2}
   \le n^{-0.05b+O(1)+o(1)}
\]
for fixed $b$, since $Dnt_0=C_0L^2$.

For the second test, after the slack bound do \emph{not} test
nontightness of the proposed jumps: this could reveal tail successors.
Expose just the disjoint tight steps of the specified climbs. Follow
each tail up to $2m$ steps, using known successors when available and
stopping at the root. No tail starts in a long prefix, and no originally
exposed step enters a prefix from outside it. Thus the first visit
to each distinct prefix requires a different fresh landing, even when
explorations coalesce. There are at most $O(Lm)$ fresh queries, each
with conditional probability at most $CL^3m/n$ of landing in the
union of prefixes by the single-entry bound. A union bound over
$b$ query positions costs at most $(CL^4m^2/n)^b=n^{-0.10b+o(1)}$.
Multiply by the first count, including the root factor once. In both
tests a sufficiently large fixed $b$ leaves failure $o(n^{-304})$.

Consider now a jump lost from $N$ to a neighbor $N'$. In their
bipartite alternating circuit start at its head column and proceed
away from this jump until the next jump, possibly returning to the
original one. All intervening edges are tight. By alternation the
endpoint is the row of a lost jump or the head column of a gained
jump. Identify a row with its column at the assignment minimum.
The two endpoints are then within tree distance $2m$, since the
circuit has at most $2m$ edges and each tight edge projects to a
single step or an identity. If the starting climb is long, the common
ancestor nearest the endpoints lies in its first $3m$ vertices and
is reached from the other endpoint in at most $2m$ steps. A lost tail
therefore gives the second test above. A gained head can account for
at most one long prefix: once its upward path enters one, it stays
on that climb for more than $2m$ further steps, and the climbs are
disjoint. This includes an immediate encounter at a common head.
The two tests and the bound on the union of gains thus bound the
union of losses by a fixed constant. Only boundedly many subsets of
the variable jumps are possible, giving $C_3$ by uniqueness of
completion. Removing all stated exceptions defines $G$ and proves
the lemma.
\end{proof}

\subsection{New rows and the residual order}

Fix a deterministic positive $s=o(t)$ and consider all tours with
$r(P)\le s$. Apply Proposition~\ref{prop:expose} at this allowance.
We use its common endpoint and agreement on $U$ only on the successful
event. To test estimates, however, we sum over \emph{all} eligible
endpoints before selecting one. In particular the probability of a
bad fresh-matrix event at any such endpoint on the good restrictions
is at most $n^{300}\Pr(G^c)=o(1)$.

Choose a fixed integer $q$ with
\[
             0.02q>302+(C_4+1)/\log 2
\]
and take $a$ from Lemma~\ref{loc:count}. With high probability every
cheap base at the common endpoint has at most $n^{0.02}$ cheap
assignments within $aD$: otherwise $F_q\ge n^{0.02q}$, and the
expected sum with good indicators is at most
$n^{300}e^{(C_4+1)L}$.

We claim also that for no base tour $T$ in the allowance are there
$q$ tours $P_1,\ldots,P_q$ in the allowance within $aD$ of $T$,
each adding at least $\lceil n^{0.41}\rceil$ changed rows relative
to $T$ outside all earlier changes. To see this, fix the data before
the residual order and a tuple counted by $F_q$ agreeing on $U$.
Write $g_i=N_0^{-1}N_i$ in row coordinates, restricted to $D_2$
since it fixes $U$. Let $S_i$ be its support and put
$B_i=S_i\setminus\bigcup_{j<i}S_j$. We test tuples with
$|B_i|\ge\lceil n^{0.41}\rceil$. By Proposition~\ref{prop:expose}
a necessary condition is that the projected base $Q$ and all $Qg_i$
be single cycles. Temporarily drop the minimum cycle length restriction
on the residual order. This costs at most $|D_2|$, since a single
cycle meets the restriction. Now $Q$ is uniform, being the uniform
order times a fixed permutation.

Each $B_i$ is a union of $O_q(L)$ intervals and whole cycles of
$g_i$. Indeed discard isolated common edges in the simple bipartite
union of the matchings. The remaining vertices have degree at least
two, and deleting at most $(q+1)C_1L$ jumps leaves a forest. Thus
the sum of degrees in excess of two is $O_q(L)$. Each nontrivial
cycle of $g_i$ uses a jump by acyclicity of the tight graph. For an
exit $x\in B_i$, $y=g_i(x)\notin B_i$, some earlier assignment
differs from $N_0$ at $y$ but agrees at $x$. It gives the column
$N_i(x)=N_0(y)$ to neither of these rows, so that column has degree
at least three. Distinct exits give distinct columns.

Adjoin to each maximal proper interval its predecessor as a marker
and close this string into a cycle. Together with the whole private
cycles these form a permutation $\beta_i$ on the set $H_i$ of private
vertices and markers, extended by the identity elsewhere. Markers
are distinct and map to unmarked vertices. Write $g_i=\xi_i\beta_i$;
$\xi_i$ fixes $B_i$ pointwise because preimages of its points under
$g_i$ and $\beta_i$ coincide. This is the interval factorization of
\cite[\S9.4]{D}.

Let $E_i$ be success of the base and the first $i$ projected tests.
In computing $\Pr(E_i)$ replace $g_i$ by
$\xi_i h\beta_i h^{-1}$ with $h$ independently uniform on $B_i$,
fixing its complement. This preserves the probability by simultaneous
conjugation: $h$ commutes with $\xi_i$ and all earlier $g_j$, and
$h^{-1}Qh$ is uniform. Given $Q$ the earlier tests are fixed. A cycle
of $Q\xi_i$ missing $H_i$ makes success impossible; otherwise erase
the complement of $H_i$ from $Q\xi_i$, which preserves its cycle
count and commutes with right multiplication supported on $H_i$.
Unconditionally $Q\xi_i$ has more than $L^2$ cycles with probability
at most $(|D_2|+1)2^{-L^2}$, since inserting each successive point
in a uniform permutation starts a new cycle with probability the
reciprocal of its index. On the complement the anchored conjugation
bound of \cite[\S8]{D} applies: there are at least $n^{0.41}$ unmarked
points, $O_q(L)$ markers and cycles of $\beta_i$, and no marker maps
to a marker. The last test has conditional probability at most
$3/|H_i|$. Hence
\[
 \Pr(E_i)\le 3n^{-0.41}\Pr(E_{i-1})+(|D_2|+1)2^{-L^2}.
\]
Iterate from $\Pr(E_0)=1/|D_2|$ and restore the length restriction.
The resulting per-tuple bound is $O_q(n^{-0.41q})$. Multiplying by
$n^{300}e^{(C_4+1)L}$ proves the claim. Neither the cycle-count
exception nor the base was conditioned on selection of the winning
path.

\subsection{Charging cells and changing prices}

For a tour $T$ and a cell $e\notin T$ put
\[
 b_e(T;s)=\max\left\{\frac1{\Delta(P,T)}:
 e\in P,\quad 0<\Delta(P,T)\le aD,\quad r(P)\le s\right\},
\]
with empty maximum zero, taking only tours. For a constant $K$
independent of $s$ we have proved enough to conclude that
\begin{equation}\label{loc:charge}
 \Pr\left\{\max_{T:\,r(T)\le s}\sum_{e\notin T}b_e(T;s)\le K\right\}
 \longrightarrow1 .
\end{equation}
Indeed the tours within $m$ contribute at most $C_3$, since a tour
at distance $k$ uses $k$ cells outside $T$. Order the others by
nondecreasing distance $k$ and charge each changed row $1/k$ at
its first occurrence in this list. Fewer than $q$ steps introduce
at least $\lceil n^{0.41}\rceil$ new rows, since keeping only those
steps can only enlarge their new sets. Each costs at most one.
The rest together cost at most
$n^{0.02}\lceil n^{0.41}\rceil/m=o(1)$. A row has at most two
tight cells on the common tree, and later occurrences carry no
larger weight. Jump cells contribute at most
$C_1L n^{0.02}/m=o(1)$. This proves \eqref{loc:charge} simultaneously
for all bases. The event in that display concerns only the original
labelled costs, not the auxiliary experiment.

\begin{proof}[Proof of Proposition~\ref{prop:local}]
Take $s=\sqrt{ut}$, so $u/s\to0$ and $s=o(t)$. At a price matrix
$Y$ with unique winner $T=\tau_*$ leave its winning prices fixed and
increase every other price by
\[
 f_e(Y)=2u\max_{\substack{P\ \mathrm{tour},\ e\in P\\
                      0<\Delta(P,T)\le aD}}
 \frac{(1-(E(P)-E(T))/s)_+}{\Delta(P,T)} .
\]
Again use zero for an empty maximum. This preserves the winner.
A competitor in the ball with excess $z\le s$ has new excess at
least $z+2u(1-z/s)\ge2u$ eventually; higher excesses cannot decrease.

The map $Y\mapsto Y+f(Y)$ is injective. Coincident images must have
the same winner and winning prices. Fixing those, each component of
$f$ is Lipschitz in the remaining prices in maximum norm with constant
$2u/s<1$, since a competitor uses exactly its distance in those
coordinates. This rules out distinct preimages.

Order the winning coordinates first on each affine piece. Only the
nonwinning diagonal block $I-B$ contributes to the Jacobian determinant.
A nonzero row $e$ of $B$ equals $2u/(s\Delta(P,T))$ on the nonwinning
cells of a maximizing tour $P$, including $e$, and vanishes elsewhere.
On the event of \eqref{loc:charge}, $b=\sum_e B_{ee}\le 2uK/s=o(1)$.
Since $0\le B_{ef}\le B_{ee}$, expanding cyclic products gives
$\operatorname{tr}(B^j)\le b^j$ for every $j\ge1$. The row sums
are at most $2u/s<1$, so
\[
 \det(I-B)=\exp\left\{-\sum_{j\ge1}\operatorname{tr}(B^j)/j\right\}
 \ge 1-b .
\]
The product exponential density ratio at image versus source is
$\exp(-\sum_e f_e)\ge e^{-2uK}$. There are finitely many affine pieces
for each $n$; ignore null boundaries and integrate over their disjoint
images. The image of the good sources has probability at least
$(1-2uK/s)e^{-2uK}(1-o(1))=1-o(1)$ and contains no competitor as in
the proposition. Raising rather than lowering prices avoids any loss
at the boundary of the positive orthant.
\end{proof}

\section{The first slope and the runner-up}\label{sec:first}
We now work in the original labelled model, with no new
conditioning on the unlabelled assignment. Put
\[
 d_P=\Delta(P,\tau_*),\quad
 Z_n=n^2\min_{P\ne\tau_*}\frac{r(P)}{d_P},
 \qquad B_n=\min_{P\ne\tau_*}r(P),
\]
where both minima are over tours. Thus $Z_n$ is a price, distinct
from the total tour cost $Z$. Write $P_1,P_2$ for the two minimizers
in this order. They are unique almost surely: for a fixed incumbent
the distinct sets of nonincumbent cells preclude an identical
linear form even after division by distance.

For any fixed $H_0>0$ let $\mathcal S_n$ be the unordered list with
multiplicities of
\[
 \left(d_P/D,\ \frac{r(P)-Z_n d_P/n^2}{v}\right),
 \qquad P\ne\tau_*,\qquad r(P)-Z_n d_P/n^2\le H_0t .
\]
The mark $d_{P_1}/D$ occurs at residual cost zero. Subtracting
the line uses the actual distance of each tour, not its quota.

\begin{theorem}\label{thm:marked}
For every fixed $C,H_0>0$,
\[
 \sup_{0\le z\le CL}\ \sup_{\mathcal B}
 \left|e^{z/2}\Pr\{Z_n>z,\ (Z_n-z,\mathcal S_n)\in\mathcal B\}
       -\Pr\{(Z_n,\mathcal S_n)\in\mathcal B\}\right|\to0 ,
\]
where the second supremum is over measurable sets in the space of
a real number and a finite list. In particular the relative survival
estimate is uniform even for probabilities that are inverse powers
of $n$.
\end{theorem}

\subsection{Two scales of small winning prices}
Write $m=\Delta(\sigma,\tau_*)$. First we check that
\begin{equation}\label{eq:super}
 \Pr(m>n^{0.9})=o(n^{-B})\qquad\text{for every fixed }B .
\end{equation}
The high-probability estimate in Proposition~\ref{prop:coarse}
alone would not give this. With failure smaller than every inverse
polynomial, the uniform permutation $\sigma$ has at most $L^2$
cycles by its cycle-count moment. Split the largest cycle's vertex
set into three uniform nearly equal parts without reading its order,
breaking size ties independently of vertex names. At threshold
$n^{-1/3}$ every row and column has degree at least $n^{2/3}/2$
and every rectangle with both sides $s=\lceil\sqrt n\rceil$
contains an edge, with the same reliability, by Chernoff and
$\binom ns^2 e^{-s^2 n^{-1/3}}$. These events survive alignment.
Uniformity of the parts given sizes and hypergeometric concentration
give every vertex at least $2s$ out-neighbors in the first part and
$2s$ in-neighbors in the third.

For one representative $i$ of each smaller cycle reserve $L^2$
four-cycles $i,x,w',y,i$ with interiors in the respective three
parts, globally disjoint internally. At most $3L^4$ vertices are
excluded. Take $s$ available choices for each of $x,y$. Fewer than
$s$ middle vertices have no incoming edge from the first set and
fewer than $s$ have no outgoing edge to the last. This supplies the
next cycle. The reserved tests of Section~\ref{sec:profile} fail
at each stage with conditional probability $2^{-L^2}$. Thus except
with superpolynomially small probability
$E(\tau_*)-E(\sigma)\le h=4L^2 n^{-1/3}$.

Apply the fresh path count of Section~\ref{sec:local}, now at
allowance $h$. For $k\ge n^{0.9}$ moved rows and $j$ jumps the
bound, apart from a common factor $10n$ and the potential exception,
is
\[
 e^{-c(k-j)^2/n}(knh)^j/(j!)^2.
\]
For $j\le k/2$ the sum is at most
$\exp(-ck^2/(4n)+2\sqrt{knh})$, superpolynomially small since
$n^3h/k^3=o(1)$. For $j>k/2$ use $(Cnh/k)^j$. Summing proves
\eqref{eq:super}.

Let $K(l)$ count prices below $l$ on $\tau_*$. We need
\begin{align}
 K(l_+)/(n^2l_+)&\ge 1/2-O(L^{-2}),\quad l_+=n^{-1.05},
         \quad\text{off a superpolynomial exception},\label{eq:plus}\\
 K(l_-)/(n^2l_-)&=1/2+o_{\Pr}(1/L),\qquad l_-=n^{-7/4}.
 \label{eq:minus}
\end{align}
For the assignment use the ranked potentials $V_i$ of
\cite[Proposition~3.10]{K} as in Section~\ref{sec:refresh}.
At $b'=nl$ the conditional indicators are independent with
probabilities $1-e^{-\rho_i}$, where $0\le\rho_i\le b'$ and
\[
 \sum_i\rho_i=(n+1)b'/2+
       n^{-1}\sum_{i<j}(b'-|V_i-V_j|)_+ .
\]
The expected second term is at most $n(b')^2/8$ by the spacing
estimate in \cite[proof of Theorem~3.13]{K}.
The linearization error is at most $n(b')^2/2$, and the conditional
variance is at most $nb'$. For $l_+$ use only the deterministic
lower bound on the mean and conditional Chernoff at relative
tolerance $L^{-2}$. The loss $n^{0.9}$ from \eqref{eq:super} is
negligible, proving \eqref{eq:plus}. For $l_-$ the variance and
mean estimates give \eqref{eq:minus} for the assignment.

To transfer the latter estimate fix a cell $e=(i,j)$. In either
problem membership of $e$ in the optimizer is a threshold test
at price $\theta_e=\min_{k\ne j}(Y_{ik}+c_k)-c_j$, where $c_k$
is the minimum completion cost omitting row $i$ upon forcing
column $k$. Ignore impossible choices. Given the other rows,
the chance a finite threshold lies in an interval of length $l$
is at most $nl$ by a union bound. Thus the probability $p_e(x)$
that the two tests disagree at price $x$ varies by at most
$2n|x-y|$ between $x,y$. Averaging over a fresh price conditioned
to be at most $\eta/n$, for $0\le x\le\eta/n$,
\[
 n^{-2}\sum_e p_e(x)
 \le 2\eta+\frac{2\E m}{n^2(1-e^{-\eta/n})}.
\]
Take $\eta=n^{-0.05}$ and integrate up to $l_-$.
By \eqref{eq:super} the expected count discrepancy divided by
$n^2l_-$ is $O(n^{-0.05})$, proving \eqref{eq:minus}.

\begin{proof}[Proof of Theorem~\ref{thm:marked}]
Put $\delta=z/n^2$. On $Z_n>z$ raise each price of the winning
tour by $\delta\min(x/l_+,1)$ at price $x$. The winner stays
strictly best, so the map is injective by inverting the winning
entries. The density loses at most $z/n$ in log. On
\eqref{eq:plus} its log Jacobian is at least
\[
 (1/2-O(L^{-2}))n^2l_+\log(1+\delta/l_+)
 \ge z/2-o(1)
\]
uniformly for $z\le CL$. Integrate over the image. The exception
is negligible even after multiplication by $e^{CL/2}$, so
\begin{equation}\label{eq:mass}
 e^{z/2}\Pr(Z_n>z)\le1+o(1)
\end{equation}
uniformly. In particular $Z_n$ is tight.

On a common set of sources of probability tending to one, every
tour with
\begin{equation}\label{eq:list}
 r(P)\le H_0t+(Z_n+CL)d_P/n^2
\end{equation}
agrees with $\tau_*$ on membership of all cells below $l_-$.
Indeed the maximal $d_P/D$ here is tight. If not, one can choose
a deterministic slowly diverging $b_n\le n^{1/8}$ with a nonvanishing
probability of exceeding $b_n$ along a subsequence. First all
distances are below $n^{-1/4}$ in fraction with high probability
since the right side is $O_{\Pr}(L/n)=o_{\Pr}(n^{-3/4})$.
Use the already proved cubic window from $b_n d_0$ to $n^{-1/4}$
to get, at $y=d_P/D\ge b_n$,
\[
 (\kappa/2)y^3\le H_0+(C+Z_n/L)y,
\]
a contradiction to tightness of $Z_n$. Hence all these excesses
are $O_{\Pr}(t)$. Through allowance $Lt$ the threshold test above
shows that the probability of any small-cell disagreement is at most
$n^2 l_- n(l_-+2Lt)=o(1)$: a small-cell price is independent of
the threshold, which would have to lie in $[-Lt,l_-+Lt]$.

On these sources \emph{lower} winning prices by
$\delta\min(x/l_-,1)$. The winner is preserved and the map is
injective. Restrict to deterministic tolerances $o(1/L)$ in
\eqref{eq:minus} holding with high probability. The log Jacobian
is $-z/2+o(1)$ uniformly, since $z^2/(n^2l_-)=o(1)$, and the
density only increases. For every tour in \eqref{eq:list} the new
excess is exactly $r(P)+z d_P/n^2$. All others have nondecreasing
excess and were already above the residual cutoff even at the
proposed new first slope $Z_n+z$. Thus the new slope is $Z_n+z$
and the residual list is unchanged. Integrate over the good sources
in any specified $\mathcal B$ to get the claimed lower inequality,
with a uniform $o(1)$ after scaling. Apply it to the complement and
use \eqref{eq:mass} for the reverse direction.
\end{proof}

\subsection{Consequences for the hard curve}
Theorem~\ref{thm:marked} gives $Z_n\Rightarrow\Exp(1/2)$ in the
rate convention. The tour $P_1$ satisfies \eqref{eq:list}; hence
$d_{P_1}=O_{\Pr}(D)$. Now $B_n\le Z_n d_{P_1}/n^2=O_{\Pr}(v)$.
Both $P_1$ and $P_2$ cost at most $\sqrt L\,v=o(t)$ above the
winner with high probability. Proposition~\ref{prop:local} therefore
puts both outside the $aD$ ball with high probability, and
\[
 a Z_n\le Z_n d_{P_2}/D\le B_n/v\le Z_n d_{P_1}/D.
\]
Also $d_{P_2}\le d_{P_1}$ by minimizing the ratio. This proves
the claimed orders and the runner-up plateau of
Theorem~\ref{thm:first}. All these comparisons concern the actual
winner, without a change of reference at the near-tie scale.

For the converse in Theorem~\ref{thm:window} intersect
$[b_n,c_n]$ with $(0,a d_0]$ when $b_n/d_0\to0$ and
$c_n/b_n\to\infty$. The resulting endpoints still have diverging
ratio. The same positive number $B_n$ cannot lie between any two
fixed positive multiples of the cube at both endpoints. This gives
the claimed failure with probability tending to one.

Finally, for $0<\epsilon<1$ put
\[
 R_n(\epsilon)=\sup\big(\{0\}\cup
 \{0<x\le1:|A_n(x)/\mathcal F(x)-1|>\epsilon\}\big).
\]
Then $R_n(\epsilon)=\Theta_{\Pr}(d_0)$. The upper bound follows
from the relative window by testing any slowly diverging multiple
of $d_0$. For the lower bound even $x=a d_0$ has ratio tending to
zero since $v/t=1/L$. In particular these results do not require
or give a limiting law for $R_n(\epsilon)/d_0$ or the whole curve
at fixed multiples of $d_0$.

\appendix
\section{Exponential accuracy at a fixed assignment price}\label{sec:rate}

We need a bound that survives selection of the cost matrix. Convergence
in probability for an unselected matrix would not suffice. The argument
below uses the finite comparisons \emph{inside} the proof of
\cite[\S11]{K}; the tail bound is not part of the statement of its
Theorem~1.1.

\begin{proposition}\label{prop:rate}
Let $M$ minimize cost in a fresh square matrix of independent rate-one
exponentials. For assignments $N$ put $R(N)=E(N)-E(M)$ and
\[
 P_n(s)=\max_N\{s d(N,M)-R(N)\},\qquad
 B=(3\kappa)^{-1/2},\quad A_*=2B/3,
\]
where $d$ is the fraction of differing rows. Suppose $T=nx^2$ satisfies
$T/L\to\infty$, $T\le n^{0.34}$. For fixed $a,\epsilon,C_1>0$,
except with probability at most
\begin{equation}\label{rate:tail}
 C\exp(-cT)+C\exp(-cL^3),
\end{equation}
all of the following hold:
\begin{align*}
 \left|P_n(ax^2)/(ax^2)^{3/2}-A_*\right|&\le\epsilon,\\
 \left|\min_{d(N,M)\ge ax}R(N)-\kappa a^3t_x\right|&\le\epsilon t_x,\\
 R(N)\le C_1t_x&\ \Longrightarrow\ n d(N,M)\le C_2D_x
 \quad\text{for every }N .
\end{align*}
Here $C_2$ depends only on $C_1$; the tail constants may depend on
the fixed parameters. The bounds are uniform for individual tests
in any such deterministic range.
\end{proposition}

\begin{proof}
Write $s=ax^2$, $h=s^{-1/2}$, $H=n/h$ and
$\ell=n/h^2=ns=aT$; thus $\ell$ is the variable called $L$ in
\cite[\S11]{K}, not our $L=\lceil\log_2 n\rceil$. We have
\[
 H=h\ell,\qquad H^2/n=\ell,\qquad
 h\gg L^{10},\qquad H/L^6\gg\ell,\qquad \ell/L\to\infty .
\]
Throughout the proof an exponential error means $C e^{-c\ell}$,
with constants allowed to depend on fixed cutoffs and tolerances.
We pay separately for a single event concerning the chart.

\paragraph{Chart and exploration.}
Use the square chart of \cite[\S\S4.2, 11.1]{K}. Given the potentials
$U$, the auxiliary map $f$ has independent row packets (diagonal,
prefix and image), with image kernel $Q$. We retain that paper's
$w_j,p_j,\mu,\pi_j$:
\[
 w_j/n\le Q(i,j)\le p_j,\qquad
 \mu=n^{-1}\sum_j w_j,\qquad \pi_j=w_j/(n\mu),\qquad \pi Q=\pi .
\]
The $w_j$ are the prefix survival probabilities for row one and
$p_j=Q(j,1)$. Require
\[
 \max_j |w_j-(1-j/n)|\le n^{-1/8},\qquad
 \max_j np_j\le C L^3,\qquad
 n^{-1}\sum_j(np_j)^r\le C\quad(1\le r\le3).
\]
The excluded probability is $O(e^{-cL^3})$. Indeed $w_1=1$ and
the others are decreasing uniform order statistics, so binomial
tails and a union bound suffice. By the spacing bound in
\cite[\S4.2]{K}, $np_j\le1+\sum_{r=j}^{n-1}Z_r/r$ with independent
unit exponentials $Z_r$. The sums are decreasing exponential order
statistics with a zero appended. Truncate the unordered sample at
$L^3$, at cost at most $ne^{-L^3}$, and apply Hoeffding to the first
three powers of one plus each truncated variable, at cost
$O(e^{-cn/L^{18}})$. Fix any remaining $U$. Then $\mu\to1/2$,
$q_n=n\sum_j\pi_j^2\to q=4/3$ and the oscillation contraction factor
of $Q$ is at most $2/3$ eventually.

Query distinct rows by following fresh images, restarting uniformly
among unused labels on a repeat. Before drawing the preceding image,
the probability of the next label $j$ is at most $p_j+2/n$ through
half the array. For the fresh runs of \cite[Lemma~11.2]{K}, with
restarts in the unused first half and only $O(H)$ exposed rows,
use $p_j+3/n$. In either case the conditional mean of the next
score $np_j$ is bounded by $n\sum_jp_j^2+3\sum_jp_j=O(1)$.
For ordinary exploration the conditional mean of $w_j$ is bounded
below by a positive constant: the unused labels contribute at least
$\sum_{\rm unused} w_j^2/n$ by minorization, and a forced uniform
restart satisfies the same lower bound. Consequently in a block of
$m\ge H$ such queries the score sum is at most $Cm$ and, for ordinary
exploration, the $w$-sum is at least $cm$, except with probability
$O(e^{-cm/L^6})$ by Azuma's inequality. One prescribed first label
does not matter. We do not condition on a restart occurring.

For a prefix of length $m$, or a layer with $O(m)$ prior rows of
total score $O(m)$, stop when the cumulative score exceeds $C'm$.
The repeat probability before stopping is $O(m/n)$ per query,
so the count exceeds $C''m^2/n$ with probability $O(e^{-cm^2/n})$
in addition to the score error. Here and below the adapted indicator
bound follows by multiplying the conditional moment factors
$1+p(e^\theta-1)$ for conditional success probabilities $p$,
or using the exponential supermartingale with compensator
$(e^\theta-1)\sum p$. We run with unlimited restarts when proving
these estimates.

For a fixed $O(H)$ run divided into bins of $u=\lfloor\tau h\rfloor$
queries, the bin averaging estimate of \cite[\S11.1]{K} also has
exponential error at any fixed tolerance. Indeed, for each bounded
test of a row packet with row mean $v$, the bounded solution of
$g-Qg=v-\pi v$ gives a martingale difference (test minus $v$,
plus $g$ at the image minus $Qg$ at the row) and a telescoping
difference. The total end and restart errors are $O_\tau(\ell)$
outside an exponential error. The sum of absolute martingale errors
over bins is the maximum over deterministic signs on the bins.
Azuma for each sign choice costs $2e^{-cH}$ at any fixed positive
fraction of $H$, against $\exp(O_\tau(\ell))$ choices. This works
also on fixed positive fractions of bins and for finitely many tests.
We use in particular $n\pi_j$, $w_j$ and prefix fractions in fixed
intervals. Their stationary limits are respectively $q$, $2/3$
and the interval masses of density $2z$ on $[0,1]$, by the prefix
survival formula in \cite[\S11.1]{K}.

\paragraph{Cyclic vertices.}
To strengthen the first-moment estimate of \cite[\S11.1]{K},
count families of $r$ disjoint map cycles on $m$ vertices.
Fix ordered lengths and initial labels. Closing each cycle costs
at most $p_j$ for its initial label $j$. In the other $m-r$ steps,
all targets must be distinct. Until a forbidden collision, each
fresh transition uses an independent draw from $\pi$ with probability
$\mu$. Pre-generate these coins and draws, ignoring all constraints
except distinctness of the common-law draws. The binomial lower tail
and the birthday bound (distinctness is maximized by uniform masses)
give $C e^{-c(m-r)^2/n}$. Summing over initial labels and dividing
by orderings and cyclic origins bounds the expected count by
\[
 C e^{-c(m-r)^2/n}\frac{C_0^r}{r!}
 \sum_{\substack{l_1+\cdots+l_r=m\\ l_i\ge1}}\prod_i l_i^{-1}
 \le C e^{-c(m-r)^2/n}\frac{[C_0(1+\log n)]^r}{r!}.
\]
For $m\ge\delta H$ and $r\le m/2$ summation costs at most
$\exp(O(\log n)-c_\delta\ell)$, including the $n$ choices of $m$;
for $r>m/2$ the factorial alone suffices. Thus more than $\delta H$
cyclic vertices have exponential error for every fixed $\delta>0$.

\paragraph{Uniform coverage.}
We replace the orbit second moment in \cite[Lemma~11.1]{K}.
For any $a_0,e>0$ we want at most $a_0hr+eH$ vertices outside the
first $\lfloor A_0H\rfloor$ queries for every family of $r$ disjoint
simple $f$-paths. Continue in doubling layers from $bH$ to $2bH$,
$b=A_0 2^j$, while $2bH\le n/2$, forcing restarts at the boundaries
and rounding down. The old set has $w$-mass at least $cbH$ except
with exponential error. As in that lemma, $N_b=\lceil Cb^2\ell\rceil$
independent uniform attempts suffice for the layer: the unlimited
run requires $O(b^2\ell)$ restarts by the preceding repeat estimate,
and each attempt succeeds with probability at least $1/2$ until
completion. Apply the lower tail extending by successes after
completion. For the final complement use all $n=O(b^2\ell)$ labels
as attempts, since then $b\asymp h$.

Given the old exploration and the list of attempts, but not its
sufficiency, test any specified $k$ attempts in isolation. Their
forward orbits before hitting the old set have union size dominated
by a sum of $k$ independent geometric variables of parameter $cb/h$
on $\{1,2,\ldots\}$. Indeed expose them in order, stopping on the
old set, a previously exposed orbit or a self-hit. The exposed union
is forward closed up to the old set, and each fresh transition hits
the old set with probability at least $cb/h$. Thus for
$\alpha_j=\alpha 2^{-j/2}$, $\beta_j=\beta 2^{-j/2}$ the probability
that some subset has union size above $\alpha_jhk+\beta_j H$ is at most
\[
 e^{-c'b\beta_j\ell}
 \sum_{k=0}^{N_b}\binom{N_b}{k}(C'e^{-c'b\alpha_j})^k
 \le e^{-c'b\beta_j\ell/2}.
\]
Here the geometric moment at $c'b/h$ is bounded, and
$b^2e^{-c'b\alpha_j}=o(b\beta_j)$ uniformly in $j$ as $A_0$ grows.
The same estimate holds for the final list.

By the interrupted-arrow count of \cite[Lemma~11.1]{K} there are
at most $r+2j+3$ path pieces in the layer in total: extra pieces
require exits from one of its two nested queried sets. Each piece
lies in the orbit of the attempt discovering its first vertex.
Apply the subset estimate to these distinct attempts, not to
independent copies of their full lengths. Summing over layers gives
the claim by choosing $\sum_j\alpha_j<a_0$, $\sum_j\beta_j<e$,
then $A_0$ large; the extra $O_\alpha(h)$ is $o(H)$. All layer
errors sum to an exponential error.

\paragraph{From the full price to the sampled optimization.}
We detail which bounds are needed from \cite[\S\S11.2--11.3]{K}.
In its units $V=nhP_n(s)$ is a cycle optimization with reward $1/h$
per vertex. Tree steps are free; off-tree steps cost the first point
of an independent rate $1/(nh)$ Poisson process for that ordered pair
plus a nonnegative shift, zero on the eligible prefix. The map and
tree agree off the cyclic rows. The sampled value $V_K$ allows open
paths at charge $K$ each; deleting an edge changes the optimum by
at most $K$. We use the deterministic dual-band argument, witness
counts and cutting and trimming of Lemmas~11.2--11.3 and
Proposition~11.4 of \cite{K}. Here are the probability substitutions.

First, in the endpoint-band proof fix the coverage sample, bin length
parameter and end-piece tolerances as in \cite[Lemma~11.2]{K}.
The preceding bounds control repeat bins, cyclic losses and end-piece
averages. Before revealing unused rows or proposals, there are at most
$3^{2A_0\ell/\tau}$ choices of two disjoint bin sets. For each required
choice the sending set has at least $c_1H$ high-prefix rows and the
target set has $w$-mass at least $c_1H$. In $\lceil B_0H\rceil$ fresh
queries the probability of needing more than $C B_0^2\ell$ starts is
\[
 O(e^{-cB_0^2\ell}+e^{-cB_0H/L^6})
\]
for $B_0$ large compared with $A_0$, including the old score in
the stopping bound. This replaces the additional exponential-moment
condition used there. Until $\lfloor\ell\rfloor$ distinct target hits,
each fresh step has hit probability at least $c_1/(2h)$, so the
shortfall costs $O(e^{-c'B_0\ell})$. To supply starts, each sending
row independently gives a first proposal through cost $W_0$ to the
first half with probability at least $W_0/(4h)$ eventually. Each
such uniform destination is usable with probability at least $1/2$
at its request. The two lower tails cost $O(e^{-c''W_0\ell})$
for $W_0$ sufficiently large compared with $B_0^2/c_1$. Choose
$B_0$, then $W_0$, to beat the bin count. These tests are simultaneous
before selecting dual variables; the deterministic band conclusion
therefore holds with exponential error.

Next use the three waves of \cite[\S11.3]{K}, of sizes
$m_i\sim\alpha_i H$, where $\alpha_0=K^6$, $\alpha_1=100K$,
$\alpha_2=10^4/K^4$. Counts $N_i$ of proposals through $K$ are
Poisson of means $Km_i/h$; deviations above any fixed positive
multiple of $\ell$ from $K\alpha_i\ell$ have exponential error.
For $i=0,1$ allocate to the first $R_i=\lfloor2K\alpha_i\ell\rfloor$
raw restart attempts in the next wave as in the deferred construction
there. The initial wave has $w$-mass at least $\alpha_0H/3$ by bin
averaging. Each subsequent fresh query hits it with probability at
least $\alpha_0/(3h)$, so the lower tail supplies the $R_i$ attempts
since $\alpha_0\alpha_{i+1}=100K\alpha_i$. Skips have conditional
probability $O_K(1/h)$ per attempt. The affordable ineligible proposals
are bounded by all points through $K$ in the strips of rank fraction
at most $K/h+2n^{-1/8}+2/n$ from \cite[\S11.3]{K}, conditionally
Poisson before revealing each wave's outgoing arrays. Also, given
the whole map, proposals from cyclic rows in the original independent
array have mean at most $\delta\ell/2$ on the event of at most
$\delta H/(2K)$ cyclic rows. Hence each exceptional count is at most
$\delta\ell$ with exponential error for any fixed $\delta>0$.
The last wave costs at most $2K^2\alpha_2\ell$ in deleted links.

Finally the two witness bounds in \cite[Lemma~11.3]{K}, after the
coverage implication, sum at most $\sum_{k\ge D_0\ell}(k+1)2^{-k}$
for sufficiently large fixed $D_0,K$. No conditioning on coverage
is used in these counts. The proof of \cite[Proposition~11.4]{K}
now gives $|V-V_K|\le\epsilon_0\ell$ with exponential error for any
fixed $\epsilon_0>0$: fix the absolute budgets, then the band and
coverage losses, then $K$ large and $\delta$ small, and finally the
sampling bin parameter $\tau$ sufficiently small. The bin parameter
used earlier for the band can be chosen separately.

\paragraph{Coupling to the ideal value.}
Use the ideal value $Z=Z_{K,\tau,\ell}$ and the couplings of
\cite[Lemma~11.5]{K}. We verify exponential errors in the order of
its conditional experiments. There are $O_K(\ell/\tau)$ bins.
At each bin start, given both histories through the first label but
not its packet, maximally couple the first repeat category (earlier
target bin, internal, or none) to the ideal contact (mass
$q\tau^2/\ell$ per earlier bin, otherwise none). Draw the actual
path conditionally on its category and share the ensuing uniform
restart mark on a matched cut. Summing over the outcome pair restores
the actual path kernel given the bin-start history. Only in this
marginal do we apply within-bin fresh-row estimates; we do not
condition them on the coupled outcomes.

Stop at score $\sum p_j>C_K/h$ on known rows, testing before each
bin for mismatches and before each image for repeats. Stopping has
exponential error.
The contact-vector calculation in \cite[Lemma~11.5]{K} bounds the
conditional mismatch probability in a bin starting at $v_1$, up to
constant factors, by
\[
 O_K(\tau^2+1/h)+u p_{v_1}+C u^2/n+
 \frac{u^2}{n}\sum_{j<i}
 \left|u^{-1}\sum_{v\in D_j}n\pi_v-q\right|,
\]
where $D_j$ are earlier bins, allowing a bounded number of wave-end
edits. The first terms use mixing before the last transition and the
pair bound for two previous-bin hits. The internal term is
$O(\tau L^3/H+\tau^2/\ell)$ per bin, hence $O_K(L^3/h+\tau)$ in total.
Replacing $q_n$ by $q$ costs $O_K(\ell n^{-1/8})=o(\ell)$ by the chart
bounds. Bin averaging bounds the predictable sum by
$C_K\tau\ell+\eta\ell$ with exponential error for fixed $\eta>0$.
Azuma over $O_K(\ell/\tau)$ bins adds at most $\eta\ell$ except
with probability $2e^{-c_K\eta^2\tau\ell}$. For stopped repeats $r$ in one bin the
bin-start marginal gives domination by $\operatorname{Bin}(u,C_K/h)$.
For $0<\tau\le1$, summing the binomial series from two yields
\[
 \mathbb E[\exp((r-1)_+)\mid\text{bin-start history}]
 \le 1+C'_K\tau^2 .
\]
Multiplication over bins gives the same order of bound with exponential
error for extra repeats. In the actual marginal the cumulative
conditional probabilities of internal hits are at most $u$ times
the total $\sum p_j$, hence $O_K(1)$ before stopping. For hits to
first or last rows of bins they are at most
$O_{K,\tau}(H\ell L^3/n)=o(\ell)$ by the maximum score, and for
cut sources at such rows at most $O_{K,\tau}(\ell/h)$ by the stopped
score. The adapted indicator bound allows $\eta\ell$ of each type
with exponential error. Uniform proposal positions at boundaries
satisfy the corresponding binomial bound.

Pair common successful restart names first in the two raw prefixes,
retaining skips and nulls as placeholders. By the prefix-set argument
of \cite[Lemma~11.5]{K} each insertion or deletion changes membership
by at most two names. Give paired slots common independent continuous
priorities after fixing the bijection. The selected sets are nested
under it, with size discrepancy at most $\eta\ell$ except for the
Poisson errors above. Thus only $O_K((\tau+\eta)\ell)+O(1)$ selections
lack common names. Couple paired sources by common uniform bin and
common cost. Conditional on both histories and allocations, couple
the actual uniform position's prefix fraction to a continuous draw
of density $2z$ by maximal agreement on interval classes of width
at most $\rho$, independently per proposal even in repeated bins.
Bin averaging makes the class mismatch probability averaged over
uniform bins arbitrarily small. A successful restart rank divided
by $n$ differs from its uniform mark by $O_K(1/h+1/n)$, by quantile
sampling on the unused set. Apart from class failures, eligibility
can differ only within $\rho+O_K(1/h+1/n)$ of the mark. Bound this
event \emph{before} conditioning on class agreement, using density
at most two. Choose $\rho$ and the averaging error small, and apply
conditional Chernoff bounds to both counts at tolerance $\eta\ell$.

The ideal marginal is essential here. Its priorities are uniform for
every history and its fresh prefix draws have the same product law
for every history and choice of source bins. Integrate out the actual
record first. Ideal contact records and restart marks have product
law by the bin-start construction, and distinct selected real slots
use distinct marks. At a fixed mark $v$ the success probability is
$1-v^2$; only after integrating the independent uniform marks do we
obtain independent tests of probability $2/3$.

In the ideal records count cut sources, cut targets and raw proposal
sources. By the incidence calculation of \cite[Lemma~11.5]{K} the
expected number of occurrences in multiply occupied bins is
$O_K(\tau\ell)$: each bin has mean $O_K(\tau)$ and second factorial
moment $O_K(\tau^2)$, using independent cuts and raw source bins
including null allocations. Changing one draw changes the count by
a constant since $j\mathbf1_{\{j\ge2\}}$ has bounded increments.
Bounded differences give exponential error at tolerance $\eta\ell$.
The edit bounds transfer this to the actual records. The deterministic
deletion and contraction argument of that lemma now applies: drop
conflicting and boundary contacts, charging at most one incoming
proposal per deleted restart, and contract the unbranched pieces.
Redistribution costs at most $2\tau$ per touched bin, with $O_K(\ell)$
such bins by the repeat and proposal counts, and rounding costs
$O_{K,\tau}(\ell/h)$. Thus $|V_K-Z|\le\epsilon_0\ell$ with exponential
error by choosing $\tau$ then $\eta$ sufficiently small.

\paragraph{Concentration and centering.}
Given the ideal cuts, use independent priorities and attributes on
$O_K(\ell)$ slots with the integrated acceptance law. Changing one
draw alters only a bounded number of links. The conditional mean
also changes by $O(K)$ per changed cut: couple the two restart
prefix \emph{sets} by a bijection fixing common names and share the
attributes and priorities under it, rather than pairing positions.
These are the bounded influences proved at the end of
\cite[Lemma~11.5]{K}. Applying bounded differences first conditionally
and then to the conditional mean over independent cut records yields
$|Z-\mathbb EZ|\le\epsilon_0\ell$ with exponential error.

Consequently $P_n(s)/s^{3/2}=V/\ell$ is within $3\epsilon_0$ of
the deterministic $\mathbb EZ/\ell$ outside \eqref{rate:tail}.
By \cite[Theorem~1.1]{K} the former converges in probability to
$A_*$ along every sequence in the range. Thus the center is eventually within
$4\epsilon_0$ of $A_*$: a violating subsequence $(n_k,T_k)$ would
force deviations above $\epsilon_0$ with probability tending to one. Take $7\epsilon_0<\epsilon$. No bias
rate for the ideal mean has been assumed.

\paragraph{Hard quotas and displacement.}
For the lower bound use $R(N)\ge s ax-P_n(s)$ at $s=(ax/B)^2$
whenever $d(N,M)\ge ax$. The limiting expression is
$(B-A_*)s^{3/2}=\kappa a^3t_x$. For the upper bound take
$s=((1+\delta)ax/B)^2$ and any optimizer $N_s$. Its distance is
between the backward and forward secant slopes of $P_n$ at $s$
with step $\delta' s$. Dividing the slopes by $\sqrt s$, the
price estimates with tolerance $\gamma$ give
$B+O(\delta'+\gamma/\delta')$ for both. Choose $\delta>0$ small,
then $\delta'$ and $\gamma$ successively small so the lower slope
exceeds $ax$ and
\[
 R(N_s)=s d(N_s,M)-P_n(s)
 \le \bigl((1+\delta)^3\kappa a^3+
 O_a(\delta'+\gamma/\delta')\bigr)t_x
 \le(\kappa a^3+\epsilon)t_x .
\]
Finally $x^2d(N,M)\le R(N)+P_n(x^2)$ gives the last assertion
with $C_2=C_1+A_*+1$. Only finitely many fixed price multipliers
and tolerances were used, so the union still has error
\eqref{rate:tail}.
\end{proof}

\section*{Research and writing}
The author directed this research. Large language models contributed
substantially to the mathematical exploration, proof proposals, writing
and adversarial review. The manuscript has not undergone independent
human peer review. No numerical experiment is used as a proof. The
numerical enclosure for the assignment coefficient is taken from
\cite{K}.

\end{document}